\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage{amsfonts}
\usepackage{amssymb, amsthm}
\usepackage{amsmath}
\usepackage{mathtools}
\numberwithin{equation}{section}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{lmodern,microtype}

\usepackage{xcolor}
\definecolor{webgreen}{rgb}{0,.5,0}
\definecolor{webbrown}{rgb}{.6,0,0}
\definecolor{RoyalBlue}{cmyk}{1, 0.50, 0, 0}
\usepackage[colorlinks=true, breaklinks=true, urlcolor=webbrown, linkcolor=RoyalBlue, citecolor=webgreen]{hyperref}

\renewcommand{\epsilon}{\varepsilon}
\renewcommand{\phi}{\varphi}

\def\ge{\geqslant}

\def\le{\leqslant}

\def\ol{\overline}
\def\wh{\widehat}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Cm}{\mathbb{C}}
\newcommand{\Cp}{\Cm_+}
\newcommand{\Cmi}{\Cm_-}

\renewcommand{\Im}{\mathop{\mathrm{Im}}\nolimits}
\renewcommand{\Re}{\mathop{\mathrm{Re}}\nolimits}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\BW}{BW}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{proposition}[thm]{Proposition}
\newtheorem{corollary}[thm]{Corollary}

\DeclareMathOperator{\sgn}{sgn}

\newcommand{\dd}{\,d}
\newcommand{\clp}{\overline{\Cp}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\cK}{\mathcal K}
\newcommand{\cW}{\mathcal W}
\newcommand{\cU}{\mathcal U}
\newcommand{\cH}{\mathcal H}
\newcommand{\db}{\bar\partial}
\title[Resonance sets on the line]{Resonance sets of compactly supported and rapidly decaying potentials on the line}
\author{Pavel Gubkin}
\address{Pavel Gubkin. Mathematical Institute, University of Bonn, Endenicher Allee 60, 53115 Bonn, Germany}
\email{gubkin@math.uni-bonn.de, gubkin.pv@yandex.ru}
\subjclass[2020]{Primary 34L25, 34L40. Secondary 30D15, 30D35, 47A40}
\keywords{Schr\"odinger operator, resonances, Jost function, inverse scattering, inverse resonance problem}
\hypersetup{pdftitle={Resonance sets of compactly supported and rapidly decaying potentials on the line},pdfauthor={Pavel Gubkin}}
\begin{document}
\begin{abstract}
We study resonance sets of Schr\"odinger operators on the real line with compactly supported potentials and with potentials $V$ that satisfy the condition $\int_\R|V(x)|^2e^{c|x|^{1+\delta}}\dd x<\infty$ for some $c,\delta>0$.
In both cases we give characterizations of the possible resonance sets and of the sets that can be contained in resonance sets.
As a corollary we obtain a description of the finite replacements of resonances.
We also confirm Backus' conjecture in the considered classes of potentials.
\end{abstract}
\maketitle

\section{Introduction and main results}

\subsection{Resonance sets}
Consider the Schr\"odinger operator $-\frac{d^2}{dx^2}+V$ on the real line and the corresponding differential equation
\begin{equation}\label{schr}
 -f''+Vf=k^2f,\qquad x\in\R.
\end{equation}
Throughout the paper $V\in L^2(\R)$ is real. In the companion paper \cite{PartI} we studied potentials satisfying, for some $x_0>0$ and every $N>0$,
\begin{equation}\label{super}
 |V(x)|\le C_Ne^{-N|x|},\qquad |x|\ge x_0.
\end{equation}
We use the term \emph{superexponentially decreasing} in this pointwise sense, as in \cite{Backus,Froese}. Here we consider the class $\cK$ of compactly supported potentials and, for each $\delta>0$, the class
\begin{equation}\label{f:class}
 \cW_\delta=\Bigl\{V\in L^2(\R):\ \int_\R V(x)^2e^{c|x|^{1+\delta}}\dd x<\infty\ \text{for some }c>0\Bigr\}.
\end{equation}
We have $\cK\subset\cW_\delta\subset L^1(\R)\cap L^2(\R)$. The class $\cW_\delta$ contains every $V\in L^2(\R)$ satisfying
\begin{equation}\label{decay}
 |V(x)|\le C\exp(-\nu|x|^{1+\delta}),\qquad |x|\ge x_0,
\end{equation}
for some $C,\nu,x_0>0$. The condition $V\in\cW_\delta$ alone need not imply the pointwise bounds \eqref{super}. Equalities and estimates for measurable potentials are understood almost everywhere.

Let $\Cp=\{k:\Im k>0\}$ and $\Cmi=\{k:\Im k<0\}$. For $k\in\clp$ the solutions of \eqref{schr} that satisfy
\[
 f_\pm(x,k)=e^{\pm ikx}(1+o(1)),\qquad x\to\pm\infty,
\]
are called the Jost solutions. Potentials in $\cK$ and $\cW_\delta$ satisfy
\begin{equation}\label{expmoments}
 \int_\R|V(t)|e^{v|t|}\dd t<\infty,\qquad v>0,
\end{equation}
hence, for each $x\in\R$, both $f_+$ and $f_-$ extend to entire functions of $k$, see \cite[Section~2]{PartI} and cf.\ \cite[Section~2.4]{Hitrik}, where superexponential decay is defined by \eqref{expmoments}. The Wronskian
\[
 w(k)=W(f_-(\cdot,k),f_+(\cdot,k)),\qquad W(u,v)=uv'-u'v,
\]
is the Jost function. We write $w=w_V$ when we need to specify the potential. Except in Appendix~\ref{app}, we assume that the operator has no eigenvalues, or equivalently that $w$ has no zeros in $\Cp$. The only possible real zero of $w$ is the origin. We call the zeros of $w$ in $\Cmi$ \emph{resonances} and denote their multiset by $\Res(V)$.

Sections~\ref{i:compact} and~\ref{i:decay} address two questions. When is a given multiset contained in $\Res(V)$ for some $V$ in the prescribed class? When is it the whole of $\Res(V)$? Section~\ref{i:changes} describes the finite changes of a resonance set possible within each class. In Section~\ref{i:bw} we state our result on Backus' conjecture.

All sums, inclusions and counts take multiplicities into account. A multiset in $\Cm\setminus\R$ is symmetric if it is invariant under $\lambda\mapsto-\ol\lambda$. Since $V$ is real, $\Lambda=\Res(V)$ is symmetric. For any multiset $\Lambda\subset\Cm\setminus\R$ put
\[
 n_\Lambda(r)=\#\{\lambda\in\Lambda:|\lambda|\le r\}.
\]

\subsection{Compactly supported potentials}\label{i:compact}
For a bounded nonzero potential with compact support we have $n_\Lambda(r)\sim 2Lr/\pi$ for $\Lambda=\Res(V)$, where $L$ is the length of the convex hull of its essential support, see Zworski~\cite[Theorem~2]{Zworski} and Froese~\cite[Theorem~1.1]{Froese}. For the inverse problem with compact support on the line see Korotyaev~\cite{Kor}. A related problem on the half-line, that of including a given set in the resonance set, was studied by Belov and Gubkin~\cite{BelovGubkin,BG2}. 

\begin{thm}\label{s:compact}
Let $\Lambda$ be a multiset in $\Cmi$. Then $\Lambda\subset\Res(V)$ for some $V\in\cK$ if and only if there is $c>0$ such that
\begin{gather}
 \sup_{x\in\R}\sum_{\lambda\in\Lambda}\frac{|\Im\lambda|}{|x-\lambda|^2}<\infty,\label{s:csum}
 \\
 |\Im\lambda|\ge c\log(e+|\lambda|),\qquad\lambda\in\Lambda .\label{s:cdepth}
\end{gather}
\end{thm}

The same conditions characterize inclusion for the Dirichlet problem on the half-line \cite[Theorem~1.2]{BG2}. The criterion for full resonance sets differs from that on the half-line, which involves a sum of Poisson kernels \cite[Theorem~1.1]{BG2}.

When is $\Lambda$ the whole resonance set? The conditions of Theorem~\ref{s:compact} are stable under finite changes in $\Cmi$, whereas adding even one point to a full resonance set is impossible by Theorem~\ref{rigid} below. For both $\cK$ and $\cW_\delta$ we recover from the points of a full resonance set the function
\[
 g(x)=\log\frac{|w_V(x)|^2}{4x^2}=-2\log|T(x)|,\qquad x>0,
\]
where $T(x)=2ix/w_V(x)$ is the transmission coefficient. We always have $g\ge0$, see \eqref{unit}. For compact support, Hadamard factorization gives the following simple expression for $g$, with $m$ the multiplicity of the zero of $w_V$ at the origin ($m=0$ if $w_V(0)\ne0$).

\begin{thm}\label{f:compact}
Let $\Lambda\subset\Cmi$ be a symmetric multiset. Then $\Lambda=\Res(V)$ for some $V\in\cK$ if and only if $n_\Lambda(r)=O(r)$ and there are $m\in\{0,1\}$ and $Q\in\R$ such that the function
\begin{equation}\label{f:gc}
 g(x)=\sum_{\lambda\in\Lambda}\log\Bigl|1-\frac{x^2}{\lambda^2}\Bigr|-2(1-m)\log x+Q,\qquad x>0,
\end{equation}
satisfies $g(x)\ge0$ for $x>0$ and
\begin{gather}\label{f:ccond}
\int_1^\infty x^2g(x)\dd x<\infty .
\end{gather}
\end{thm}

The proof reduces Korotyaev's characterization of Jost functions for compactly supported potentials \cite[Theorem~1.2]{Kor} to conditions on $\Lambda$ alone. The potential is in general nonunique, see Zworski~\cite{Isopolar} and Korotyaev~\cite[Theorem~1.2(iii)]{Kor}. For uniqueness and stability results using additional data on the zeros of a reflection coefficient see Bledsoe~\cite{Bledsoe}.

\subsection{Potentials with prescribed decay}\label{i:decay}
For a nonzero compactly supported potential the counting function of the resonances grows linearly, and the resonances lie below a logarithmic curve, see Proposition~\ref{c:more} and Theorem~\ref{s:compact}. For bounded compactly supported potentials, Christiansen and Cunningham~\cite[Theorem~1.1]{CC} bound the density of resonances above logarithmic curves in terms of the singular support of $V$. We first describe what remains of these two properties in the classes $\cW_\delta$. Throughout the paper
\[
 \rho_\delta=1+\frac1\delta .
\]
For potentials satisfying \eqref{expmoments}, Hitrik bounded the number of scattering poles in discs and in horizontal strips and the depth of the poles in terms of exponential moments of $V$ \cite[Theorems~2.6, 3.11 and~3.14]{Hitrik}. These bounds imply the next theorem. We give a short proof in Section~\ref{data}.

\begin{thm}\label{order}
Let $\delta>0$ and $V\in\cW_\delta$. Then $w$ has order at most $\rho_\delta$, $n_{\Res(V)}(r)=O(r^{\rho_\delta})$, and there are $c,C>0$ such that
\begin{equation}\label{strip}
 |\Im\lambda|\ge c(\log|\lambda|)^{1/\rho_\delta}-C,\qquad
 \lambda\in\Res(V),\quad |\lambda|\ge1.
\end{equation}
\end{thm}

There are also bounds from below. Let
\[
 \rho(\Lambda)=\inf\{a>0:\ \sum_{\lambda\in\Lambda}|\lambda|^{-a}<\infty\}
\]
be the convergence exponent of a multiset $\Lambda$. If $V\ne0$ and $w$ has finite order $\rho$, then $\rho(\Res(V))=\rho\ge1$ and
\[
 \limsup_{r\to\infty}\frac{n_{\Res(V)}(r)}r>0,
\]
see Proposition~\ref{lower}. In particular, every nonzero $V\in\cW_\delta$ has infinitely many resonances.

Every order $\rho\in[1,\rho_\delta]$ occurs even for continuous potentials of unbounded support satisfying \eqref{decay}. For instance, we construct a potential with $|V(x)|\le C\exp(-c e^{2|x|})$ whose Jost function has order one and infinite type. We also show that the exponent $1/\rho_\delta$ in \eqref{strip} cannot be increased. Both constructions are given in Section~\ref{examples}.

Which multisets can be included in the resonance set of a potential in $\cW_\delta$?

\begin{thm}\label{s:main}
Let $\delta>0$ and let $\Lambda$ be a multiset in $\Cmi$. For $Y>0$ put
\[
 N_\Lambda(Y)=\sup_{x\in\R}\#\{\lambda\in\Lambda:\ |\Re\lambda-x|\le Y,\ |\Im\lambda|\le Y\}.
\]
Then $\Lambda\subset\Res(V)$ for some $V\in\cW_\delta$ if and only if there are $c,C>0$ such that
\begin{gather}
 |\Im\lambda|\ge c\,\log^{1/\rho_\delta}(e+|\lambda|),\qquad \lambda\in\Lambda,\label{s:depth}\\
 N_\Lambda(Y)\le CY^{\rho_\delta},\qquad Y\ge1.\label{s:count}
\end{gather}
In this case the potential can be chosen continuous and satisfying \eqref{decay}.
\end{thm}

Estimate \eqref{s:depth} describes the resonance-free region of Theorem~\ref{order}. Estimate \eqref{s:count} counts the points in $2Y$ by $Y$ rectangles adjacent to the real axis. Both conditions are stable under finite changes in $\Cmi$.

The local count is essential even when $n_\Lambda$ grows very slowly. For example, take $\lambda_j=2^j-ij$ with multiplicity $\lceil j^{\rho_\delta+1}\rceil$, $j\ge1$. Then \eqref{s:depth} holds and $n_\Lambda(r)=O((\log r)^{\rho_\delta+2})$, but $N_\Lambda(j)\ge j^{\rho_\delta+1}$, so no $V\in\cW_\delta$ has all these resonances.

Under \eqref{s:depth}, Lemma~\ref{s:boxes} shows that \eqref{s:count} holds if and only if there is a constant $C>0$ such that
\begin{equation}\label{s:growth}
 \sup_{x\in\R}\sum_{\lambda\in\Lambda,\ |\Im\lambda|\le Y}\frac{|\Im\lambda|}{|x-\lambda|^2}\le C(1+Y)^{1/\delta},\qquad Y>0.
\end{equation}
We use this bound on the sum of Poisson kernels in the proof. Formally setting $\delta=\infty$ in \eqref{s:depth} and \eqref{s:growth} gives \eqref{s:cdepth} and \eqref{s:csum}. For compactly supported potentials the bound $N_\Lambda(Y)=O(Y)$ follows from Korotyaev's Carleson measure estimate for the resonances shifted by $-i$ \cite[Theorem~2.1(ii)]{KorEst}. This bound cannot replace \eqref{s:csum}. For $\lambda_j=-ij$, $j\ge1$, the count is linear but the sum in \eqref{s:csum} diverges at $x=0$.

We turn to the full resonance sets for the classes $\cW_\delta$. The function \eqref{f:gc} now needs normalizing terms. Let $q\ge0$ be an integer and let $\Lambda\subset\Cmi$ be a symmetric multiset with $\sum_{\lambda\in\Lambda}|\lambda|^{-2q-2}<\infty$. For $m\in\{0,1\}$ and a real polynomial $Q$ of degree at most $q$ put
\begin{equation}\label{f:g}
 g(x)=\sum_{\lambda\in\Lambda}\Bigl(\log\Bigl|1-\frac{x^2}{\lambda^2}\Bigr|+\sum_{j=1}^q\frac{x^{2j}}{j}\Re\lambda^{-2j}\Bigr)+Q(x^2)-2(1-m)\log x,\qquad x>0 .
\end{equation}
For $q=0$ this is the function \eqref{f:gc}. If $V\in\cW_\delta$, $\Lambda=\Res(V)$ and $q=\lfloor\rho_\delta/2\rfloor$, then by Hadamard's theorem $e^{g(x)}=|w_V(x)|^2/(4x^2)$ for $x>0$, where $m$ is the multiplicity of the zero of $w_V$ at the origin and $Q$ is a suitable polynomial.

\begin{thm}\label{f:W}
Let $\delta>0$, $q=\lfloor\rho_\delta/2\rfloor$, and let $\Lambda\subset\Cmi$ be a symmetric multiset. Then $\Lambda=\Res(V)$ for some $V\in\cW_\delta$ if and only if the following three conditions hold.
\settowidth{\leftmargini}{\upshape(1)\hspace{\labelsep}}
\begin{enumerate}
\item $N_\Lambda(Y)=O(Y^{\rho_\delta})$ as $Y\to\infty$.
\item For some $m\in\{0,1\}$ and some real polynomial $Q$ of degree at most $q$, the function $g$ in \eqref{f:g} satisfies $g(x)\ge0$ for $x>0$ and
\begin{equation}\label{f:base}
 \int_1^\infty x^2g(x)\dd x<\infty .
\end{equation}
\item For some $C>0$ and all integers $n>\max(3,\rho_\delta)$,
\begin{equation}\label{f:pw}
 \int_{e^n}^\infty x^2\Bigl|\Re\sum_{\lambda\in\Lambda}\frac1{(x-\lambda)^n}\Bigr|\dd x\le\Bigl(\frac{C}{n^{1/\rho_\delta}}\Bigr)^n .
\end{equation}
\end{enumerate}
\end{thm}

The conditions $g\ge0$ and \eqref{f:base} have the same form as in Theorem~\ref{f:compact}. They correspond to $V\in L^2(\R)$, while the bounds \eqref{f:pw} control the decay of $V$. The weight $x^2$ also occurs in the trace identities of Zakharov and Faddeev~\cite[Section~3]{ZF}. For a Schwartz potential without eigenvalues, writing $g(x)=-2\log|T(x)|$, we have
\[
 \int_\R V(t)^2\dd t=\frac8\pi\int_0^\infty x^2g(x)\dd x,
\]
see also Laurens~\cite[(1.4) and (1.10)]{Laurens}. In the normalization of Maspero and Schaad~\cite[(1.10)]{MS}, $xg(x)/\pi$ is the action density for the KdV equation.

The bound of order $n$ in \eqref{f:pw} involves only the part $x\ge e^n$ of the real axis. The sums there can be expressed in terms of the derivatives of $g$. Indeed, for integers $n>\rho_\delta$ the polynomial terms of \eqref{f:g} disappear after $n$ differentiations, and by the symmetry of $\Lambda$
\begin{equation}\label{f:gn}
 \frac{(-1)^{n-1}}{2\,(n-1)!}\,g^{(n)}(x)=\Re\sum_{\lambda\in\Lambda}\frac1{(x-\lambda)^n}-\frac{1-m}{x^n},\qquad x>0 ,
\end{equation}
with an absolutely convergent sum. For $\delta>1$ the function $g$ is the same as in Theorem~\ref{f:compact}. In that theorem the bound $n_\Lambda(r)=O(r)$ takes the place of both the count in rectangles and the estimates \eqref{f:pw}. For an alternative criterion in terms of the derivatives of a single entire function see Proposition~\ref{f:Wh}.

For $\epsilon\ge0$ we denote by $H^\epsilon(\R)$ the Sobolev space of functions $f\in L^2(\R)$ such that
\[
 \int_\R(1+\xi^2)^\epsilon|\wh f(\xi)|^2\dd\xi<\infty,\qquad \wh f(\xi)=\int_\R f(t)e^{-i\xi t}\dd t .
\]

Even an arbitrarily small amount of Sobolev regularity simplifies the criterion from Theorem~\ref{f:W}. A single weighted integral then replaces \eqref{f:base} and the entire family of bounds \eqref{f:pw}. Any extra power $x^{2\epsilon}$ with $0<\epsilon\le1$ suffices. The second part of the next theorem shows that the slower weights $\exp(\log^\gamma(2+x))$, $0\le\gamma<1$, can fail even to guarantee realization in $\cW_\delta$.

\begin{thm}\label{f:smooth}
Let $\delta>0$, $q=\lfloor\rho_\delta/2\rfloor$ and $0<\epsilon\le1$. Let $\Lambda\subset\Cmi$ be a symmetric multiset. Then $\Lambda=\Res(V)$ for some $V\in\cW_\delta\cap H^\epsilon(\R)$ if and only if $N_\Lambda(Y)=O(Y^{\rho_\delta})$ and, for some $m$ and $Q$, the function $g$ satisfies $g(x)\ge0$ for $x>0$ and
\begin{equation}\label{f:test}
 \int_1^\infty x^{2+2\epsilon}g(x)\dd x<\infty .
\end{equation}
For every $0\le\gamma<1$ there is a symmetric multiset $\Lambda\subset\Cmi$ which is not the resonance set of any $V\in\cW_\delta$, although $N_\Lambda(Y)=O(Y^{\rho_\delta})$ and, for some $m$ and $Q$, $g\ge0$ and
\[
 \int_1^\infty x^2\exp\bigl(\log^\gamma(2+x)\bigr)\,g(x)\dd x<\infty .
\]
\end{thm}

The sufficiency proofs in Theorems~\ref{f:W} and~\ref{f:smooth} use Lemma~\ref{f:balance}. It factors any even entire function $H$ nonnegative on $\R$ as $H(z)=Z(z)Z(-z)$, with $Z$ entire and
\[
 |Z(z)|^2\le C(2+|\Im z|)^C\max_{|\zeta-z|\le1}|H(\zeta)|.
\]

In Theorems~\ref{f:compact}, \ref{f:W} and~\ref{f:smooth} there is at most one admissible pair $(m,Q)$ for a given $\Lambda$. Indeed, two choices give functions whose difference is a polynomial in $x^2$ plus a multiple of $\log x$. Since both functions are integrable at infinity, this difference vanishes identically. Thus each criterion depends only on the points of $\Lambda$.

\subsection{Finite changes of the resonance set}\label{i:changes}
For superexponentially decreasing potentials one may add any finite symmetric multiset in $\Cmi$ to a resonance set \cite[Theorem~1.1]{PartI}. In $\cK$ and $\cW_\delta$ even a single addition is impossible. The key restriction is that the Jost function has finite order. Within this class the resonance set determines the Jost function, although translations of the potential leave the resonance set unchanged.

For multisets $\mathcal A$ and $\mathcal B$ write $\mathcal A\sqcup\mathcal B$ for their union with multiplicities added and, if $\mathcal A\subset\mathcal B$, $\mathcal B\setminus\mathcal A$ for their difference with multiplicities subtracted.

\begin{thm}\label{rigid}
Let $V$ and $\widetilde V$ satisfy \eqref{expmoments}. Suppose $w_V$ and $w_{\widetilde V}$ have finite order and
\[
 \Res(\widetilde V)\sqcup\mathcal A=\Res(V)\sqcup\mathcal B
\]
for finite multisets $\mathcal A,\mathcal B$ of nonzero points. Then
\begin{equation}\label{quot}
 \frac{w_{\widetilde V}(k)}{w_V(k)}
 =\frac{\prod_{b\in\mathcal B}(1-b/k)}{\prod_{a\in\mathcal A}(1-a/k)},
 \qquad \sum_{a\in\mathcal A}a^2=\sum_{b\in\mathcal B}b^2.
\end{equation}
In particular, one cannot add or remove a nonempty finite multiset. If both potentials are smooth with all derivatives integrable, then $\mathcal A=\mathcal B$.
\end{thm}

Which of the changes allowed by Theorem~\ref{rigid} occur? In the classes $\cK$ and $\cW_\delta$ the answer is given by one inequality on the real axis.

\begin{thm}\label{m:main}
Let $\mathcal C$ be one of the classes $\cK$, $\cW_\delta$. Let $V\in\mathcal C$, $\Lambda=\Res(V)$ and $m=\ord_0w_V$. Let $\mathcal A\subset\Lambda$ and $\mathcal B\subset\Cmi$ be finite symmetric multisets without common points. Put
\begin{gather}
 R(k)=k^{\#\mathcal A-\#\mathcal B}\,\frac{\prod_{b\in\mathcal B}(k-b)}{\prod_{a\in\mathcal A}(k-a)},\notag\\
 \varrho(k)=R(k)R(-k)=k^{2(\#\mathcal A-\#\mathcal B)}\,\frac{\prod_{b\in\mathcal B}(k^2-b^2)}{\prod_{a\in\mathcal A}(k^2-a^2)} .\label{m:rho}
\end{gather}
The multiset $(\Lambda\setminus\mathcal A)\sqcup\mathcal B$ is $\Res(\widetilde V)$ for some $\widetilde V\in\mathcal C$ if and only if
\begin{gather}
 m+\#\mathcal A-\#\mathcal B\in\{0,1\},\qquad \sum_{a\in\mathcal A}a^2=\sum_{b\in\mathcal B}b^2,\label{m:cond}\\
 \varrho(x)\,|w_V(x)|^2\ge4x^2,\qquad x>0.\label{m:ineq}
\end{gather}
In this case $w_{\widetilde V}=Rw_V$. For $\mathcal C=\cK$ the convex hulls of the essential supports of $V$ and $\widetilde V$ have the same length.
\end{thm}

The simplest change is the replacement of one pair of resonances.

\begin{corollary}\label{m:pair}
Let $\mathcal C$ be one of the classes $\cK$, $\cW_\delta$, let $V\in\mathcal C$ and $a\in\Res(V)\setminus i\R$. Let $b\in\Cmi\setminus i\R$, $b\ne a,-\ol a$, and let $\Lambda'$ be obtained from $\Res(V)$ by replacing one copy of the pair $\{a,-\ol a\}$ by the pair $\{b,-\ol b\}$.
\begin{enumerate}
\item If $\Lambda'$ is the resonance set of a potential in $\mathcal C$, then $\Re b^2=\Re a^2$.
\item If $\Re b^2=\Re a^2$ and $|b|>|a|$, then $\Lambda'$ is the resonance set of a potential in $\mathcal C$.
\item If $\Re b^2=\Re a^2$ and $|b|<|a|$, then $\Lambda'$ is the resonance set of a potential in $\mathcal C$ if and only if
\begin{equation}\label{m:eta}
 |a|^4-|b|^4\le\inf_{x>0}\,|x^2-a^2|^2\Bigl(1-\frac{4x^2}{|w_V(x)|^2}\Bigr).
\end{equation}
\end{enumerate}
\end{corollary}

Thus a pair can always be moved outwards along the curve $\Re(k^2)=\Re(a^2)$, a hyperbola when $\Re(a^2)\ne0$. To see what obstructs an inward move, let $r_+$ be the right reflection coefficient. By \eqref{coeff} and \eqref{unit}, $|r_+(x)|^2=1-4x^2/|w_V(x)|^2$ for $x>0$. The infimum in \eqref{m:eta} is positive precisely when $ r_+(x)\ne0$ for $x\ge 0$ and 
\[
       \liminf_{x\to\infty}x^2|r_+(x)|>0,
\]
where $r_+(0)$ is defined by continuity. Indeed, $|x^2-a^2|$ never vanishes on the real axis and is asymptotic to $x^2$ at infinity. If $w_V(0)\ne0$, then $|r_+(0)|=1$. If $w_V(0)=0$, one must also check that $B_V(0)\ne0$.

For compactly supported potentials absolutely continuous on $\R$ with $V'\in L^1(\R)$, Korotyaev studied moves of a resonance in \cite[Theorem~1.3(ii)]{Kor}. Under this regularity assumption the infimum in \eqref{m:eta} vanishes, so only outward moves are possible.

Theorem~\ref{m:sob} gives the exact Sobolev threshold for moving a pair. An inward move requires $V\notin H^{1/2}(\R)$. An outward move produces a potential outside $H^{1/2}(\R)$ even if $V\in C_c^\infty(\R)$. For every $0<\epsilon<1/2$, if $V\in H^\epsilon(\R)$, then moves in either direction produce potentials in $H^\epsilon(\R)$.

\subsection{The Blaschke condition and compact support}\label{i:bw}
Backus~\cite[Definition~1.2, Conjecture~1.4]{Backus} conjectured that the Breit--Wigner series
\[
 \BW(V)=-\sum_{\lambda\in\Res(V)}\frac{\Im\lambda}{|\lambda|^2}
\]
converges if and only if $V$ has compact support. The points of $\Res(V)$ do not accumulate at zero, hence the series converges if and only if
\begin{equation}\label{blaschke}
 \sum_{\lambda\in\Res(V)}\frac{|\Im\lambda|}{1+|\lambda|^2}<\infty,
\end{equation}
that is, the resonances satisfy the Blaschke condition in $\Cmi$. Compact support is known to imply convergence \cite[Theorem~1.1]{Backus}. Assuming Froese's conjecture and additional hypotheses, Backus~\cite[Theorem~1.10]{Backus} proved divergence for potentials of unbounded support. For general superexponentially decreasing potentials, convergence need not imply compact support. Some such potentials of unbounded support have only finitely many resonances \cite[Corollary~1.3]{PartI}. In the classes $\cW_\delta$ the conjecture holds, and one can also detect compact support from the counting function alone.

\begin{thm}\label{bw}
If $V\in\cW_\delta$ for some $\delta>0$, then the following conditions are equivalent.
\begin{enumerate}
\item The resonances satisfy the Blaschke condition.
\item The Jost function has exponential type.
\item The potential has compact support.
\item $n_{\Res(V)}(r)=O(r)$ as $r\to\infty$.
\end{enumerate}
\end{thm}

The convergence exponent alone cannot detect compact support. Section~\ref{examples} gives a potential of unbounded support with
\[
 \rho(\Res(V))=1,\qquad \limsup_{r\to\infty}\frac{n_{\Res(V)}(r)}r=\infty .
\]

More generally, under \eqref{expmoments}, conditions $(1)$, $(2)$ and $(4)$ are equivalent whenever $w$ has finite order. All four are equivalent if $kB(k)$ has finite order, where $B$ is the scattering coefficient in \eqref{coeff}. Finite order of $w$ alone does not suffice for $(2)\Rightarrow(3)$. There are superexponentially decreasing potentials of unbounded support whose Jost functions coincide with those of compactly supported potentials \cite[Theorem~1.4]{PartI}.

\subsection{Structure of the paper}
Section~\ref{data} collects the scattering estimates and proves Theorem~\ref{order}. Sections~\ref{type} and~\ref{growth} relate the Blaschke condition and the counting function to the growth of $w$ and prove Theorem~\ref{bw}. Section~\ref{changes} proves Theorem~\ref{rigid}, and Section~\ref{examples} establishes sharpness in Theorem~\ref{order}. Section~\ref{subsets} treats subsets of resonance sets. Sections~\ref{fullaux}--\ref{compact} give the proofs for full sets. Section~\ref{moves} treats finite changes within each class and their effect on smoothness. Appendix~\ref{app} allows eigenvalues.

\subsection*{AI disclosure}
All results of this paper were obtained in interaction with AI models of Anthropic (Claude Opus~5.5, Claude Opus~5.6 and Claude Fable~5.2) and OpenAI (Astra~6.2 and Astra~6.3). The same models helped to write the first draft of the paper. Claude Opus~5.6 formalized the main results in Lean~4, see~\cite{Formalization}. The details of the proofs have not been checked by a human.

\section{Scattering data}\label{data}

\subsection{The direct problem}
For a potential $V$ define the scattering coefficients $B=B_V$ and $D=D_V$ by
\begin{equation}\label{coeff}
 B(k)=-\frac{W(f_-(\cdot,k),f_+(\cdot,-k))}{2ik},\qquad D(k)=\frac{w(k)}{2ik},\qquad k\ne0.
\end{equation}
Since $W(f_+(\cdot,k),f_+(\cdot,-k))=-2ik$, these are the coefficients of $f_-(\cdot,k)$ in the basis $f_+(\cdot,\pm k)$:
\begin{equation}\label{decomp}
 f_-(x,k)=B(k)f_+(x,k)+D(k)f_+(x,-k),\qquad k\ne0.
\end{equation}
Thus $1/D$ and $B/D$ are the transmission and right reflection coefficients. Taking the Wronskian of \eqref{decomp} with the same identity at $-k$ and using $W(f_-(\cdot,k),f_-(\cdot,-k))=2ik$, we obtain
\[
 D(k)D(-k)-B(k)B(-k)=1.
\]
By \eqref{coeff}, both $kD$ and $kB$ are entire. By reality, $D(-\ol k)=\ol{D(k)}$ and $B(-\ol k)=\ol{B(k)}$. In particular
\begin{equation}\label{unit}
 |w(t)|^2=4t^2(1+|B(t)|^2),\qquad t\in\R\setminus\{0\}.
\end{equation}
Thus $w$ has no nonzero real roots, and $m=\ord_0 w\in\{0,1\}$. Here $\ord_0$ denotes the multiplicity at zero. Put $M(v)=\int_\R |V(t)|e^{v|t|}\dd t$. For $k=u+iy$, $a=\max(0,-y)$, $|k|\ge1$, we have
\begin{align}
 |w(k)-2ik|&\le M(0)+|k|^{-1}e^{M(0)}M(2a)^2,\label{boundw}\\
 2|kB(k)|&\le e^{M(0)}M(2|y|),\qquad
 tB(t)=o(1),\quad t\in\R,\ |t|\to\infty.\label{boundb}
\end{align}
See \cite[Lemma~2.1]{PartI} and use $B_{V(-\cdot)}(k)=-B_V(-k)$ in the lower half-plane. Estimate \eqref{boundw} also follows from \cite[(2.38)--(2.39)]{Hitrik}. The results of \cite[Sections~2 and~8]{PartI} and the support criterion \cite[Theorem~7.1]{PartI} are stated there for potentials satisfying \eqref{super}. Their proofs use the decay of $V$ only through the finiteness of $M(v)$ for all $v$, so they apply to every potential satisfying \eqref{expmoments}. Consequently
\begin{equation}\label{normal}
 D(k)=1+O_Y(1/|k|),\qquad |k|\to\infty,\quad \Im k\ge-Y.
\end{equation}
In particular only finitely many resonances lie above any horizontal line.

Let $V\in\cW_\delta$ and $\sigma=\rho_\delta$. Since $2v|t|\le\frac c2|t|^{1+\delta}+C_cv^\sigma$, the Cauchy--Schwarz inequality gives
\begin{equation}\label{growthbound}
 M(v)^2\le\int_\R V(t)^2e^{c|t|^{1+\delta}}\dd t\,\int_\R e^{2v|t|-c|t|^{1+\delta}}\dd t\le Ce^{Cv^\sigma},\qquad v\ge0.
\end{equation}
Hence $w$ and $kB$ have order at most $\sigma$. Moreover, $\log|w(k)|\le C(1+|k|)^\sigma$ by \eqref{boundw}, and Jensen's formula gives $n_{\Res(V)}(r)=O(r^\sigma)$. At a large zero $\lambda$ of $w$, \eqref{boundw} gives $|\lambda|\le C M(2|\Im\lambda|)$. This proves \eqref{strip} and Theorem~\ref{order}. We will also use
\begin{equation}\label{flip}
 E(k)=D(k)D(-k)=1+B(k)B(-k),\qquad
 w(k)w(-k)=4k^2E(k).
\end{equation}
The orders of the two functions $w(k)$ and $k^2E(k)$ agree. Indeed, $|w(-k)|\ge|k|$ for large $k\in\ol{\Cmi}$ by \eqref{normal}, and $w$ grows at most linearly in $\clp$.

\subsection{The inverse problem}
The following consequence of the Marchenko equations is convenient for keeping track of the decay rate. For the inverse problem in the normalization of \eqref{coeff} see \cite[Sections~3, 4]{PartI}, based on \cite[Theorem~5.3]{Bo}. For the classical theory see \cite[Chapter~3]{Marchenko}.

\begin{lemma}\label{real}
Let $B$ be entire, $B(-\ol k)=\ol{B(k)}$, and assume that for every $Y>0$
\begin{equation}\label{uniform}
 |B(u+iy)|\le C_Y(1+|u|)^{-4},\qquad |y|\le Y.
\end{equation}
There is a real continuous potential satisfying \eqref{super}, without eigenvalues, with $B_V=B$ and $w(0)=0$. Its resonances are the zeros of $E=1+B(k)B(-k)$ in $\Cmi$, and $1\le|D|\le C$ in $\clp$. For all sufficiently large $x>0$ and all $Y\ge1$ we have
\begin{equation}\label{tail}
 |V(\pm x)|\le C e^{-2xY}\int_{\R+iY}|kB(\pm k)|\,|dk|.
\end{equation}
The constant and the threshold for $x$ are independent of $Y$.
\end{lemma}
\begin{proof}
We have $E(t)=1+|B(t)|^2\ge1$ for $t\in\R$. By \eqref{uniform} and continuity, $\Re E>1/2$ in some strip about $\R$. There $L=\Log E$ is even and $O((1+|u|)^{-8})$. Put
\[
 \mathcal C g(k)=\frac{1}{2\pi i}\int_\R\frac{g(t)}{t-k}\dd t,\qquad k\notin\R.
\]
Set $D=\exp(\mathcal C L)$ above $\R$ and $D=E\exp(\mathcal C L)$ below it. Moving the contour slightly down proves that these functions agree by continuation, and gives $D=1+O(1/|k|)$ at infinity in $\clp$. Oddness of $\mathcal C L$ gives \eqref{flip}. The real part of $\mathcal C L$ in $\Cp$ is half the Poisson integral of $L$, proving the bounds on $D$. Also $D(-\ol k)=\ol{D(k)}$.

Now \cite[Lemma~3.2]{PartI} applies. With the space variable reflected in the left Marchenko equation, the two kernels are
\[
 M_\pm(t)=\frac1{2\pi}\int_{\R+iY} r_\pm(k)e^{ikt}\dd k,\qquad
 r_+(k)=B(k)/D(k),\quad r_-(k)=-B(-k)/D(k).
\]
By \cite[Lemma~3.1]{PartI}, for large $x$ we have
\[
 |V(\pm x)|\le16\left(\sup_{t\ge2x}|M_\pm'(t)|+
                  \int_{2x}^\infty |M_\pm'(t)|\dd t\right).
\]
The kernels are independent of $Y$. Differentiation under the integral and $1+Y^{-1}\le2$ give \eqref{tail}.
\end{proof}

\section{The Blaschke condition and exponential type}\label{type}
In this section and in Section~\ref{growth} we write $\Lambda=\Res(V)$ and $n(r)=n_\Lambda(r)$.

\begin{proposition}\label{finitebw}
If $w$ has finite order, then \eqref{blaschke} holds if and only if $w$ has exponential type.
\end{proposition}
\begin{proof}
If $w$ has exponential type, take $A$ larger than its type. The function $e^{-iAk}w(k)/(k-i)$ is bounded on $\R$ and on $-i\R_+$. The Phragm\'en--Lindel\"of principle in the two lower quadrants makes it bounded in $\Cmi$, so its zeros satisfy the Blaschke condition.

Conversely, suppose \eqref{blaschke} holds. With $m=\ord_0w$ put
\[
 \Omega(z)=w(-z)(z+i)^{m-1}(-z)^{-m},\quad
 u=\log|\Omega|,\quad \zeta_j=-\lambda_j,\quad \lambda_j\in\Lambda.
\]
Then $\Omega$ is regular and nonzero on $\R$, and $u(x+iy)\to\log2$ as $|x|\to\infty$ for each fixed $y\ge0$ by \eqref{normal}. Let $P$ be the Poisson integral in $\Cp$ of the bounded continuous function $u|_\R$. Put
\[
 G(z)=\sum_j\log\left|\frac{z-\ol{\zeta_j}}{z-\zeta_j}\right|
 =\frac12\sum_j\log\left(1+\frac{4\Im z\,\Im\zeta_j}{|z-\zeta_j|^2}\right).
\]
By \eqref{blaschke} the convergence is locally uniform in $\clp$ away from the zeros. The logarithmic singularities cancel in $u+G$. Hence $v=u+G-P$ extends by odd reflection to a harmonic function on $\Cm$, and
\[
 v(re^{i\theta})=\sum_{l\ge1}c_l r^l\sin(l\theta),\qquad c_l\in\R.
\]

Fix $q>\max(1,\ord w)$, where $\ord w=\limsup_{r\to\infty}\log\log(e+\max_{|k|=r}|w(k)|)/\log r$. Then $u^+(z)\le C(1+|z|)^q$ in $\clp$ and $n(r)=O(r^q)$ by Jensen's formula. On the upper semicircle $|z|=r$, the part of $G$ with $|\zeta_j|\ge2r$ is bounded by $8r\sum_j\Im\zeta_j/|\zeta_j|^2$. Every remaining term is at most
\[
 \tfrac12\log\big(1+8/\sin^2(\theta-\arg\zeta_j)\big),
\]
whose integral over $[0,\pi]$ is independent of $\zeta_j$. Thus $\int_0^\pi v^+\dd\theta=O(r^q)$. Since $|\sin(l\theta)|\le l\sin\theta$ there, orthogonality gives
\[
 |c_l|r^l\le\frac{2l}\pi\int_0^\pi |v|\sin\theta\dd\theta
 =\frac{2l}\pi\left(2\int_0^\pi v^+\sin\theta\dd\theta-\frac\pi2c_1r\right).
\]
It follows that $v=\Im Q$ for a polynomial $Q$ with real coefficients.

To bound its degree, consider the line $\Im z=1$. We have
\begin{equation}\label{green}
 G(x+i)=\Im Q(x+i)+o(1),\qquad |x|\to\infty,
\end{equation}
since $P(x+i)\to\log2$. Moreover $G(x+i)$ is integrable against $\dd x/(1+x^2)$. Indeed, a zero $\zeta=t+is$ with $s\ge2$ contributes at most
\[
 \int_\R\frac{2s}{(x-t)^2+(s-1)^2}\,\frac{\dd x}{1+x^2}
 =\frac{2\pi s}{s-1}\frac{s}{|\zeta|^2}\le\frac{4\pi s}{|\zeta|^2},
\]
by the semigroup property of the Poisson kernel. The finitely many other terms have at worst logarithmic singularities and decay quadratically. Now \eqref{green} implies that the polynomial $\Im Q(x+i)$ is constant. Thus $\deg Q\le1$ and
\[
 u(z)=P(z)-G(z)+c_1\Im z\le\|P\|_\infty+|c_1|\Im z,\qquad z\in\Cp.
\]
Together with \eqref{normal} this proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bw}]
Assume \eqref{expmoments} and suppose that $F(k)=kB(k)$ has finite order, as it does for $V\in\cW_\delta$ by \eqref{boundb} and \eqref{growthbound}. Then $w$ has finite order by \eqref{flip}. For any such $w$, Proposition~\ref{finitebw} gives $(1)\Leftrightarrow(2)$. Jensen's formula applied to $w(k)/k^m$, $m=\ord_0 w$, gives $(2)\Rightarrow(4)$. Conversely, if $n(r)=O(r)$, then Lemma~\ref{peaks} below with $a=1$ gives $\max_{|k|\le r}\log|w(k)|=O(r)$, proving $(4)\Rightarrow(2)$. Compact support implies exponential type of $w$ by \eqref{boundw}. It remains to prove $(2)\Rightarrow(3)$.

By the support criterion \cite[Theorem~7.1]{PartI}, a consequence of classical scattering theory \cite{Hitrik,HitrikStability,Marchenko}, it suffices to show that $F$ has exponential type. Suppose $F\not\equiv0$. The entire function
\[
 H(k)=-F(k)F(-k)=w(k)w(-k)/4-k^2
\]
has exponential type and is bounded on $\R$ by \eqref{boundb}. Its zeros satisfy the Blaschke condition in both half-planes, by the quadrant argument above. Write $Z$ for the nonzero roots of $F$. By Jensen's formula $n_Z(r)=O(r)$. The symmetry $F(-\ol k)=-\ol{F(k)}$ gives
\[
 \left|\sum_{z\in Z,\ |z|\le r}z^{-1}\right|\le\sum_{z\in Z}\frac{|\Im z|}{|z|^2}<\infty.
\]
It follows that $\Pi(k)=\prod_{z\in Z}(1-k/z)e^{k/z}$ has exponential type. Indeed for $|k|=r\ge1$ the tail $|z|>2r$ contributes at most $Cr^2\sum_{|z|>2r}|z|^{-2}=O(r)$ to $\log|\Pi|$. For $|z|\le2r$ the exponential terms contribute $O(r)$ by the preceding bound, and $\sum_{|z|\le2r}\log(1+r/|z|)=O(r)$ by partial summation.

By Hadamard factorization $F=k^l e^P\Pi$ with $P$ a polynomial. Factoring $H$ with the product $\Pi(k)\Pi(-k)$ shows that $P(k)+P(-k)$ is affine, hence constant. By symmetry of $F$ and $\Pi(-\ol k)=\ol{\Pi(k)}$, the odd part of $P$ is purely imaginary on $\R$. Write $P=P(0)+i\phi$ with $\phi$ a real odd polynomial. If its leading term is $\alpha k^d$, $d\ge3$, take $a=-\sgn\alpha$. Then
\[
 \Im\phi(x+ia)=-d|\alpha|x^{d-1}+O(|x|^{d-2}).
\]
Since $F$ is bounded on this line by \eqref{boundb}, $|\Pi(x+ia)|\le Ce^{-cx^2}$. By the Paley--Wiener theorem the Fourier transform of $x\mapsto\Pi(x+ia)$ has compact support. The Gaussian bound makes this transform entire, a contradiction to $\Pi(0)=1$. Thus $\deg\phi\le1$, as required.
\end{proof}

\section{Growth and the counting function}\label{growth}

We use the compactness theorem for subharmonic functions \cite[Theorem~4.1.9]{Ho}. A sequence locally bounded above on a domain has a subsequence converging in $L^1_{\loc}$ to a subharmonic function unless it tends to $-\infty$ locally uniformly. We recall a useful consequence. If $v_j\to v$ in $L^1_{\loc}$ and $z_j\to z$, then $\limsup v_j(z_j)\le v(z)$. Indeed, apply the sub-mean inequality on discs of fixed radius about $z_j$, pass to the limit and then let the radius tend to zero. In particular, when $v$ is continuous, $v_j\le v+o(1)$ locally uniformly.

\begin{lemma}\label{peaks}
Suppose $w$ has finite order and $a>0$. If $n(r)=O(r^a)$, then
\[
 L(r):=\max_{|k|\le r}\log|w(k)|=O(r^a).
\]
If $n(r)=o(r^a)$, then $L(r)=o(r^a)$.
\end{lemma}
\begin{proof}
Suppose first that $L(r)/r^a$ is unbounded at infinity. Choose $R_j\to\infty$ along which this ratio tends to infinity. Fix $b>\max(a,\ord w)$ and choose $r_j\ge R_j$ maximizing $L(t)/t^b$ for $t\ge R_j$. Such a maximum exists since the quotient tends to zero and is eventually positive. Then
\[
 L(r_j)/r_j^a\to\infty,\qquad L(Tr_j)\le T^b L(r_j),\qquad T\ge1.
\]
Thus $v_j(z)=\log|w(r_jz)|/L(r_j)$ are locally bounded above. They converge to zero locally uniformly in $\Cp$ by \eqref{normal}. Their Riesz measures $(2\pi)^{-1}\nabla^2 v_j$, where $\nabla^2$ is the planar Laplacian, have mass $(n(Tr_j)+m)/L(r_j)\to0$ in each closed disc about zero of radius $T>0$. Every subsequential $L^1_{\loc}$ limit is therefore harmonic in the plane and zero in $\Cp$, hence identically zero. This contradicts $\max_{|z|\le1}v_j=1$ by compactness and the sub-mean inequality.

If $n(r)=o(r^a)$, the first assertion gives local upper bounds for $r^{-a}\log|w(rz)|$ as $r\to\infty$. The same argument gives the zero limit and $L(r)=o(r^a)$.
\end{proof}

\begin{proposition}\label{lower}
Let $V\ne0$ and let $w$ have finite order $\rho$. Then $\rho(\Lambda)=\rho\ge1$ and
\[
 \limsup_{r\to\infty}\frac{n(r)}r>0.
\]
\end{proposition}
\begin{proof}
If $n(r)=o(r)$, then $w$ has zero exponential type. By \eqref{normal} the function $w(k)/(k-i)$ is bounded on $\R$. The Phragm\'en--Lindel\"of principle for zero exponential type in a half-plane bounds it in $\Cmi$. Thus $w$ has at most linear growth in the plane, so $w(k)=2ik+b$ by \eqref{normal}. By symmetry $b$ is real. Now \eqref{unit} and \eqref{boundb} give $b^2=4t^2|B(t)|^2\to0$, hence $B=0$ and $D=1$. The Marchenko equation gives $V=0$, a contradiction.

It follows that $\sum_{\lambda\in\Lambda}|\lambda|^{-1}=\infty$, since convergence would imply $n(r)=o(r)$ by splitting off a finite sum. Jensen's formula gives $\rho(\Lambda)\le\ord w$. For every $a>\rho(\Lambda)$ we have $n(r)=o(r^a)$, so Lemma~\ref{peaks} gives $\ord w\le a$. This proves equality.
\end{proof}

In particular, convergence of $\sum_{\lambda\in\Lambda}|\lambda|^{-\rho}$ at $\rho=\ord w>0$ implies minimal type.

\section{Finite changes of the resonance set}\label{changes}

\begin{proof}[Proof of Theorem~\ref{rigid}]
Put $\widetilde w=w_{\widetilde V}$, $m=\ord_0 w$ and $\widetilde m=\ord_0\widetilde w$. The two functions
\[
 k^m\widetilde w(k)\prod_{a\in\mathcal A}(k-a),\qquad
 k^{\widetilde m}w(k)\prod_{b\in\mathcal B}(k-b)
\]
have finite order and the same zeros. By Hadamard factorization their ratio is $e^P$ for a polynomial $P$. By \eqref{normal} it is asymptotic in $\clp$ to $k^{m-\widetilde m+\#\mathcal A-\#\mathcal B}$. A nonconstant $P$ would have $|\Re P|\asymp |k|^{\deg P}$ along some ray in $\Cp$. Thus $P$ is constant, $e^P=1$ and
\begin{equation}\label{difference}
 \#\mathcal B-\#\mathcal A=m-\widetilde m.
\end{equation}
This proves the quotient formula.

Write $R=\widetilde w/w$. If $B_V(t),B_{\widetilde V}(t)=o(|t|^{-N})$ on the real axis, then by \eqref{unit}
\[
 R(t)R(-t)=\frac{1+|B_{\widetilde V}(t)|^2}{1+|B_V(t)|^2}=1+o(|t|^{-2N}).
\]
Expanding the logarithm of the rational function on the left at infinity gives
\begin{equation}\label{moments}
 \sum_{a\in\mathcal A}a^{2j}=\sum_{b\in\mathcal B}b^{2j},\qquad 1\le j\le N.
\end{equation}
We may take $N=1$ by \eqref{boundb}. If one of the multisets is empty, the other has at most one element by \eqref{difference}, and \eqref{moments} excludes a single nonzero element.

For smooth potentials with integrable derivatives, Lemma~\ref{smooth} below allows every $N$. Thus $R(k)R(-k)=1$ identically, and the multisets of squares of $\mathcal A$ and $\mathcal B$ coincide, as seen by writing the two products in $1/k^2$. Cancel common points first. All remaining points are in $\Cmi$, where squaring is injective. This proves the theorem.
\end{proof}

\begin{lemma}\label{smooth}
If $V$ is smooth and $V^{(j)}\in L^1(\R)$ for every $j\ge0$, then $B(t)=O_N(|t|^{-N})$ on $\R$ for every $N$.
\end{lemma}
\begin{proof}
We give the argument of \cite[Lemma~7.3]{PartI} without the assumption of compact support. Put $m_-(x,k)=e^{ikx}f_-(x,k)$, $\eta_0=1$, and
\[
 \eta_{j+1}(x)=\eta_j'(x)-\int_{-\infty}^x V(t)\eta_j(t)\dd t.
\]
Every derivative of $V$ is bounded and tends to zero at both ends by integrability of that derivative and the next one. Inductively $\eta_j$ is bounded and all its positive order derivatives are bounded and integrable. Moreover $\eta_j(-\infty)=0$ for $j>0$. Since $m_-''-2ikm_-'=Vm_-$, the remainder $v=m_--\sum_{j=0}^n(2ik)^{-j}\eta_j$ satisfies
\[
 v(x)=\int_{-\infty}^x\frac{e^{2ik(x-t)}-1}{2ik}
 \big(Vv-(2ik)^{-n}\eta_{n+1}'\big)(t)\dd t
\]
for real $k\ne0$, by the zero initial data at $-\infty$. Iteration gives $\|v\|_\infty=O(|k|^{-n-1})$. Substitute the expansion into
\[
 2ikB(k)=\int_\R e^{-2ikt}V(t)m_-(t,k)\dd t,
\]
see \cite[(2.8)]{PartI}. Integration by parts $n$ times in each term gives $kB(k)=O(|k|^{-n})$.
\end{proof}

Without the finite order assumption one may, for instance, add any finite symmetric multiset in $\Cmi$ by \cite[Theorem~1.1]{PartI}. The new Jost function necessarily has infinite order if the original one had finite order. For a replacement of $\{a,-\ol a\}$ by $\{b,-\ol b\}$, \eqref{moments} requires $\Re(a^2)=\Re(b^2)$. This necessary condition alone does not establish that the replacement can be made.

\section{Examples and the resonance-free region}\label{examples}

\subsection{Prescribing the order}
Let $s>1$, $\rho=s/(s-1)$ and $c_s=(s-1)s^{-\rho}$. Consider
\[
 B(k)=\int_\R e^{-ikt}\exp(-(1+t^2)^{s/2})\dd t.
\]
Then for every $N$ and some $K_N$,
\begin{equation}\label{laplace}
 |B(u+iy)|\le C_N(1+|u|)^{-N}(1+|y|)^{K_N}e^{c_s|y|^\rho}.
\end{equation}
Indeed, integrate by parts $N$ times against $e^{-iut}$. The integrand after differentiation is bounded by a polynomial in $1+|t|+|y|$ times $\exp(|yt|-|t|^s)$. On $|t|\le1+(2|y|)^{\rho-1}$ the exponent is at most $c_s|y|^\rho$, and outside this interval it is at most $-|t|^s/2$. Integrating over the unit interval to the right of $(y/s)^{\rho-1}$ also gives $\log B(iy)\ge c_sy^\rho-C(1+y)$ for $y\ge1$. Thus $E=1+B^2$ and $w$ have order $\rho$. Taking $Y=s(2x)^{s-1}$ in \eqref{tail} gives
\begin{equation}\label{explicit}
 |V(x)|\le C(1+|x|)^K e^{-(2|x|)^s}.
\end{equation}
As $\rho>1$, Theorem~\ref{bw} implies that the support is unbounded.

For order one take instead $B(k)=\int_\R e^{-ikt-\cosh t}\dd t$. For $y\ge1$ we have
\[
 B(iy)\ge e^{y\log y-ey},\qquad
 |B(u+iy)|\le C_N(1+|u|)^{-N}2^y\Gamma(y+N).
\]
For the lower bound integrate over $[\log y,\log y+1]$. For the upper bound integrate by parts against $e^{-ikt}$, using $|k|\ge\max(1,|u|)$ and
$|(\partial_t^N e^{-\cosh t})|\le C_N e^{N|t|-e^{|t|}/2}$. The same argument gives \eqref{uniform} on fixed strips. Stirling's formula shows that $E=1+B^2$ and $w$ have order one and infinite type. Taking $N=3$, $Y=e^{2x}/2$ in \eqref{tail} yields
\[
 |V(\pm x)|\le C(1+Y)2^Y\Gamma(Y+3)e^{-2xY}
 \le C\exp(-e^{2x}/2+7x),\qquad x\ge1.
\]
This example satisfies \eqref{decay} for every $\delta>0$. Together with \eqref{explicit} for $s\ge1+\delta$ it gives all the orders $\rho\in[1,\rho_\delta]$ in the class $\cW_\delta$.

\subsection{Sharpness of the resonance-free region}
Let $\sigma=1+1/\delta$, $\gamma=\max(1,\sigma-1)$, $h_j=\lceil j^\delta\rceil$, $j\ge1$, and $N\ge4$ an integer. Put
\begin{equation}\label{rows}
 \begin{aligned}
 P(k)&=\prod_{j\ge1}(1-e^{-2\pi h_j+2\pi ik})(1-e^{-2\pi h_j-2\pi ik}),\\
 B(k)&=\left(\frac{\sin k}{k}\right)^N P(k),\qquad
 E(k)=1+B(k)^2,\qquad d_\delta=2\pi/\sigma.
 \end{aligned}
\end{equation}
The product converges locally uniformly. Its zeros are $m\pm ih_j$, $m\in\Z$, with repetitions counted. Write $\mu_H=\#\{j:h_j=H\}$.

\begin{proposition}\label{periodic}
The potential of Lemma~\ref{real} for \eqref{rows} satisfies \eqref{decay} for every $\nu<2^{1+\delta}/((1+\delta)(2\pi)^\delta)$. We have
\begin{equation}\label{rowlimit}
 \liminf_{\lambda\in\Lambda,\ |\lambda|\to\infty}
 \frac{|\Im\lambda|}{(\log|\lambda|)^{1/\sigma}}
 =\left(\frac{N}{d_\delta}\right)^{1/\sigma}.
\end{equation}
\end{proposition}
\begin{proof}
Put $A(h)=2\pi\sum_j(h-h_j)_+$ for $h\ge0$. Comparison with $2\pi\int_0^\infty(h-t^\delta)_+\dd t$ gives
\[
 d_\delta h^\sigma-C(1+h)^\gamma\le A(h)\le d_\delta h^\sigma .
\]
Indeed rounding costs $O(h^{1/\delta})$ and replacing the sum by the integral costs $O(h)$. Also $\mu_H=O((1+H)^{(\sigma-2)_+})$ by counting integers in $((H-1)^{1/\delta},H^{1/\delta}]$. Consequently
\[
 \sum_j e^{-2\pi|h-h_j|}\le C(1+h)^{(\sigma-2)_+}.
\]
For $k=u-ih$, factor out the terms of modulus greater than one in the product. The logarithm of their combined modulus is $A(h)$. The remaining logarithms are of the form $\log|1-e^{-2\pi|h-h_j|\pm2\pi iu}|$ and $\log|1-e^{-2\pi(h+h_j)-2\pi iu}|$. Hence
\begin{equation}\label{rowsP}
 \log|P(u-ih)|\le d_\delta h^\sigma+C(1+h)^\gamma,
\end{equation}
and the reverse estimate with $-C(1+h)^\gamma$ holds outside discs of radius $1/8$ about the zeros. For the latter bound, use $|\log|1-z||\le2|z|$ for $|z|\le1/2$ and compactness modulo the period for the remaining factors.

Since $|\sin k/k|\le Ce^{|\Im k|}/(1+|k|)$, Lemma~\ref{real} applies. Taking $Y=(2x/(2\pi))^\delta$ in \eqref{tail} gives the claimed decay, since $d_\delta Y^\sigma-2xY=-2xY/(1+\delta)$ and $\gamma<\sigma$. At a resonance $|B|=1$, so
\[
 N\log(1+|\lambda|)\le d_\delta|\Im\lambda|^\sigma+C(1+|\Im\lambda|)^\gamma .
\]
For large integers $m$ take a height $H=h_j\le\log m$ such that
\begin{equation}\label{rowcond}
 d_\delta H^\sigma\ge N\log m+C_1(1+H)^\gamma.
\end{equation}
On $|k-(m-iH)|=1/8$ we have $|\sin k|\ge\sinh(H-1/8)$, so the lower bound in \eqref{rowsP} gives $|B|>1$ if $C_1$ is large. By Rouch\'e's theorem $E$ has precisely $2\mu_H$ zeros in this disc. To see that such heights exist, take the height immediately after the largest distinct height $H'$ failing \eqref{rowcond}. Then $H'=O((\log m)^{1/\sigma})$ and $H-H'=O((1+H')^{(1-1/\delta)_+})$ by the mean value theorem. Thus
\[
 d_\delta H^\sigma=N\log m+O((1+\log m)^{\gamma/\sigma}),\qquad H\le\log m
\]
for large $m$. This proves \eqref{rowlimit}.
\end{proof}

By \eqref{rowlimit} the exponent in \eqref{strip} cannot be increased.

\section{Subsets of resonance sets}\label{subsets}

In this section $\sigma=\rho_\delta$ and $k=u+iy$. For $\lambda\in\Cmi$ we write $\lambda=a_\lambda-iy_\lambda$ with $y_\lambda>0$. For a multiset $\Lambda\subset\Cmi$ we denote by $P_\Lambda^Y(x)$ the sum in \eqref{s:growth}.

\subsection{Rectangles}
\begin{lemma}\label{s:boxes}
Let $\Lambda\subset\Cmi$ be a multiset with $\inf_\Lambda y_\lambda>0$. The following conditions are equivalent: estimate \eqref{s:growth} holds for some $C$; we have $N_\Lambda(Y)\le CY^\sigma$ for $Y\ge1$ and some $C$; for some $C$
\begin{equation}\label{s:box}
 \#\{\lambda\in\Lambda:\ |a_\lambda-x|\le L,\ y_\lambda\le Y\}\le C\,L\,Y^{1/\delta},\qquad x\in\R,\quad L\ge Y\ge1 .
\end{equation}
\end{lemma}
\begin{proof}
Assume \eqref{s:growth} and let $L\ge Y\ge1$. If $|a_\lambda-x|\le L$ and $y_\lambda\le Y$, then one of the intervals $[a_\lambda,a_\lambda+L]$, $[a_\lambda-L,a_\lambda]$ lies in $[x-L,x+L]$, so
\[
 \int_{x-L}^{x+L}\frac{y_\lambda\dd t}{(t-a_\lambda)^2+y_\lambda^2}\ge\arctan\frac{L}{y_\lambda}\ge\frac\pi4 .
\]
Integrating \eqref{s:growth} over $[x-L,x+L]$ gives \eqref{s:box}. Taking $L=Y$ in \eqref{s:box} bounds $N_\Lambda(Y)$. Conversely, if $N_\Lambda(Y)\le CY^\sigma$ and $L\ge Y\ge1$, cover $[x-L,x+L]$ by at most $2L/Y$ intervals of length $2Y$ to obtain \eqref{s:box}.

Finally, assume \eqref{s:box}. Fix $x\in\R$ and $Y'\ge1$, and consider the points with $Y'/2<y_\lambda\le Y'$. At most $CY'^{\sigma}$ of them satisfy $|a_\lambda-x|\le Y'$, and each contributes at most $2/Y'$ to the Poisson sum. For $i\ge1$, at most $C2^iY'^{\sigma}$ of them satisfy $2^{i-1}Y'<|a_\lambda-x|\le2^iY'$, and each contributes at most $4^{1-i}/Y'$. Hence this layer contributes at most $6CY'^{1/\delta}$. The same count with $Y'=1$ bounds the contribution of the points with $y_\lambda\le1$ by $C(4+1/\inf_\Lambda y_\lambda)$. Summing over $Y'=2^j$, $1\le 2^j<2Y$, gives \eqref{s:growth}.
\end{proof}

Since \eqref{s:depth} implies $y_\lambda\ge c$, by Lemma~\ref{s:boxes} the conditions of Theorem~\ref{s:main} hold if and only if \eqref{s:depth} and \eqref{s:growth} hold. We prove the theorem in this form.

\subsection{Necessity}
Let $V\in\cW_\delta$ and $\Lambda\subset\Res(V)\cap\Cmi$. We allow eigenvalues here. Thus the zeros of $w$ in $\Cp$ are finitely many simple points $i\kappa_1,\dots,i\kappa_J$, $J\ge0$, see Appendix~\ref{app}. Estimate \eqref{s:depth} for the points of large modulus is \eqref{strip}. The finitely many remaining points have positive depth, and \eqref{s:depth} follows after decreasing $c$.

To prove \eqref{s:growth}, fix $\eta\ge1$ larger than all $\kappa_j$. The function
\[
 \frac{2ik}{w(k)}\prod_{j=1}^J\frac{k-i\kappa_j}{k+i\kappa_j}
\]
is analytic in $\Cp$ and continuous on $\clp$. Its modulus is at most one on $\R$ by \eqref{unit}, and it tends to one at infinity in $\clp$ by \eqref{normal}. By the maximum principle
\begin{equation}\label{s:below}
 |w(u+i\eta)|\ge2c_0|u+i\eta|,\qquad u\in\R,\qquad c_0=\prod_{j=1}^J\frac{\eta-\kappa_j}{\eta+\kappa_j}>0 .
\end{equation}
Fix $Y\ge\eta$ and consider $F(z)=w(z-2iY)/(z+i)$ for $z\in\Cp$. By \eqref{boundw} and \eqref{growthbound}
\[
 \log\sup_{\Cp}|F|\le C_1(1+Y)^\sigma .
\]
The points $\zeta_\lambda=\lambda+2iY$, $\lambda\in\Lambda$, $y_\lambda\le Y$, are zeros of $F$ in $\Cp$. Dividing $F$ by finite Blaschke products and applying the maximum principle, we get
\[
 \sum_{\lambda\in\Lambda,\ y_\lambda\le Y}\log\left|\frac{z-\ol{\zeta_\lambda}}{z-\zeta_\lambda}\right|
 \le C_1(1+Y)^\sigma-\log|F(z)|,\qquad z\in\Cp .
\]
Take $z=x+i(2Y+\eta)$. By \eqref{s:below}, $|F(z)|\ge2c_0\eta/(2Y+\eta+1)$. Since $|z-\ol\zeta|^2=|z-\zeta|^2+4\Im z\,\Im\zeta$, we obtain
\begin{equation}\label{s:green}
 \sum_{\lambda\in\Lambda,\ y_\lambda\le Y}\frac12\log\left(1+\frac{4(2Y+\eta)(2Y-y_\lambda)}{(x-a_\lambda)^2+(\eta+y_\lambda)^2}\right)\le C_2(1+Y)^\sigma,\qquad x\in\R .
\end{equation}
Consider a term with $Y/2\le y_\lambda\le Y$ and put $t=(x-a_\lambda)^2+y_\lambda^2$. Then $\eta\le Y\le2y_\lambda$, so the denominator in \eqref{s:green} is at most $9t$, and the numerator is at least $8Y^2$. Thus the quotient is at least $q_0=8Y^2/(9t)$, and $q_0\le32/9$ since $t\ge Y^2/4$. By concavity of the logarithm, $\frac12\log(1+q_0)\ge q_0/5\ge Yy_\lambda/(6t)$. Hence
\begin{equation}\label{s:layer}
 \sum_{\lambda\in\Lambda,\ Y/2\le y_\lambda\le Y}\frac{y_\lambda}{|x-\lambda|^2}\le\frac{6C_2(1+Y)^\sigma}{Y}\le C_3Y^{1/\delta},\qquad Y\ge\eta .
\end{equation}
Given $Y\ge\eta$, apply \eqref{s:layer} with $Y2^{-i}$ in place of $Y$ for all $i\ge0$ such that $Y2^{-i}\ge\eta$, and sum the geometric series. The remaining points of $\Lambda$ have depth less than $\eta$. There are finitely many of them by \eqref{normal}, and each contributes at most $1/y_\lambda$. This proves \eqref{s:growth}.

\subsection{The weight}
We turn to sufficiency. Assume \eqref{s:depth} and \eqref{s:growth}. Replacing $\Lambda$ by the smallest symmetric multiset containing it, we may assume that $\Lambda$ is symmetric. This at most doubles the constant in \eqref{s:growth}. By Lemma~\ref{real} it suffices to find an entire function $B$ such that
\begin{gather}
 B(-\ol k)=\ol{B(k)},\qquad |B(u+iy)|\le C(1+|u|)^{-4}\exp(A|y|^\sigma),\label{s:goalbound}\\
 B(k)=1+O\big((k-\lambda)^{m}\big),\quad B(-k)=-1+O\big((k-\lambda)^{m}\big),\qquad k\to\lambda,\label{s:goalnodes}
\end{gather}
for every $\lambda\in\Lambda$ of multiplicity $m$. Indeed, \eqref{s:goalnodes} gives $E(k)=1+B(k)B(-k)=O((k-\lambda)^m)$, so $\Lambda\subset\Res(V)$ for the potential of Lemma~\ref{real}. By \eqref{tail} and \eqref{s:goalbound}, for $Y\ge1$ and large $x$,
\[
 |V(\pm x)|\le C(1+Y)\exp(-2xY+AY^\sigma)\le C'\exp(-2xY+A_1Y^\sigma).
\]
Taking $Y=(x/A_1)^{\delta}$ gives $|V(\pm x)|\le C'\exp(-A_1^{-\delta}x^{1+\delta})$. Thus $V$ is continuous and satisfies \eqref{decay}.

We construct $B$ by solving a $\db$-equation with a weight that is singular at the prescribed points. This is the interpolation method of \cite{BelovGubkin,BG2}. The Blaschke product used there for compact support is not available, and we replace it by a sum of local weights. Let $N=\Lambda\sqcup(-\Lambda)$ be the multiset of nodes. For $\zeta\in N$ put $d_\zeta=|\Im\zeta|$ and $r_\zeta=d_\zeta/4$. Define
\[
 \tau(z)=
 \begin{cases}
  \log|z|^2+1-|z|^2,&|z|<1,\\
  0,&|z|\ge1,
 \end{cases}
 \qquad
 \psi(k)=\sum_{\zeta\in N}\tau\Big(\frac{k-\zeta}{r_\zeta}\Big).
\]
The function $\tau$ is nonpositive and continuously differentiable off zero. In the sense of distributions,
\begin{equation}\label{s:local}
 \nabla^2\,\tau\Big(\frac{k-\zeta}{r_\zeta}\Big)=4\pi\delta_\zeta-\frac{4}{r_\zeta^2}\mathbf 1_{\{|k-\zeta|<r_\zeta\}} ,
\end{equation}
where $\delta_\zeta$ is the unit mass at $\zeta$. By \eqref{s:depth} we have $d_\zeta\ge c$, and by \eqref{s:growth} the nodes are locally finite. So is the sum defining $\psi$.

\begin{lemma}\label{s:weight}
We have $\psi\le0$ and $\nabla^2\psi\ge-C_4(1+y^2)^{\sigma/2-1}$ in the sense of distributions.
\end{lemma}
\begin{proof}
By symmetry let $y<0$. Suppose $|k-\zeta|<r_\zeta$. Then $\zeta\in\Lambda$,
\[
 \tfrac45|y|<d_\zeta<\tfrac43|y|,\qquad |\Re\zeta-u|<d_\zeta/4 .
\]
The Poisson kernel of such a node at the point $u$ is at least $16/(17d_\zeta)\ge12/(17|y|)$. By \eqref{s:growth} with $Y=4|y|/3$, the number of such nodes is at most $C|y|(1+|y|)^{1/\delta}$. For each of them $4/r_\zeta^2\le100/y^2$. Moreover $|y|\ge3c/4$. By \eqref{s:local} the negative part of $\nabla^2\psi$ at $k$ is at most $C(1+|y|)^{1/\delta}/|y|\le C_4(1+y^2)^{(1/\delta-1)/2}$, and $1/\delta-1=\sigma-2$.
\end{proof}

Put $\eta_0=\min(c,1/4)$ with $c$ from \eqref{s:depth} and $h(u)=\eta_0\log^{1/\sigma}(e+|u|)$. Then $h\ge\eta_0$, and $h$ is Lipschitz with constant less than $1/10$. For a node $\zeta$ we have $d_\zeta\ge h(\Re\zeta)$. If $|k-\zeta|<r_\zeta$, then $|y|>\frac34d_\zeta$ and $h(u)\le h(\Re\zeta)+d_\zeta/40\le\frac{41}{40}d_\zeta$. Therefore
\begin{equation}\label{s:clear}
 |y|>0.73\,h(u)\quad\text{on}\quad\bigcup_{\zeta\in N}\{|k-\zeta|<r_\zeta\},\qquad
 \psi(k)=0\quad\text{for}\quad|y|\le0.73\,h(u).
\end{equation}
For a constant $A_0>0$ put
\[
 \phi(k)=\psi(k)+A_0(1+y^2)^{\sigma/2}-6\log(1+|k|^2).
\]
We have $\nabla^2(1+y^2)^{\sigma/2}=\sigma(1+y^2)^{\sigma/2-2}(1+(\sigma-1)y^2)\ge\sigma\min(1,\sigma-1)(1+y^2)^{\sigma/2-1}$ and $\nabla^2\log(1+|k|^2)=4(1+|k|^2)^{-2}\le4(1+y^2)^{\sigma/2-1}$. By Lemma~\ref{s:weight}, $\nabla^2\phi\ge0$ if $A_0$ is large. Locally $\phi$ is the sum of finitely many functions $\log|k-\zeta|^2$ and a continuous function, so it is subharmonic. We also require $A_0(\eta_0/2)^\sigma\ge15$.

\subsection{Solution of the interpolation problem}
Let $\chi$ be a smooth function on $[0,\infty)$ with values in $[0,1]$, equal to zero on $[0,0.5]$ and to one on $[0.7,\infty)$. Put
\[
 F_0(u+iy)=-\sgn(y)\,\chi\big(|y|/h(u)\big).
\]
This function is Lipschitz. By \eqref{s:clear} it equals $1$ on the discs about the points of $\Lambda$ and $-1$ on the discs about the points of $-\Lambda$. The function $G_0=\db F_0$ is bounded and supported in
\[
 K=\{u+iy:\ 0.5\,h(u)\le|y|\le0.7\,h(u)\}.
\]
On $K$ we have $\psi=0$ by \eqref{s:clear}, $|y|^\sigma\ge(\eta_0/2)^\sigma\log(e+|u|)$ and $1+|k|^2\le2(e+|u|)^2$. Hence
\[
 \int_\Cm|G_0|^2e^{-\phi}\dd m_2\le C\int_\R h(u)(e+|u|)^{12-A_0(\eta_0/2)^\sigma}\dd u<\infty .
\]
By H\"ormander's theorem \cite[Theorem~4.4.2]{HoSCV} there is a solution of $\db v=G_0$ such that
\begin{equation}\label{s:hormander}
 \int_\Cm|v|^2e^{-\phi}(1+|k|^2)^{-2}\dd m_2\le\int_\Cm|G_0|^2e^{-\phi}\dd m_2 .
\end{equation}
Since $\db(F_0-v)=0$, the function $B_1=F_0-v$ is entire after a change on a set of measure zero. Let $\zeta\in N$ have multiplicity $m$. On the disc $|k-\zeta|<r_\zeta$ the function $F_0$ is constant, so $v$ is analytic there. Near $\zeta$ we have $\phi(k)\le m\log|k-\zeta|^2+C$, and the integral in \eqref{s:hormander} is finite. Hence $v$ vanishes at $\zeta$ to order at least $m$, and
\begin{equation}\label{s:nodes}
 B_1(k)=\pm1+O\big((k-\zeta)^m\big),\qquad k\to\zeta\in\pm\Lambda .
\end{equation}

We now estimate $B_1$. Since $\psi\le0$, \eqref{s:hormander} gives
\[
 \int_\Cm|v|^2(1+|k|^2)^{4}\exp\big(-A_0(1+y^2)^{\sigma/2}\big)\dd m_2<\infty .
\]
Fix $k_0=u_0+iy_0$ and let $\mathcal D$ be the disc of radius $r_0=\eta_0/10$ about $k_0$. The mean value inequality for $|B_1|^2$ gives
\[
 |B_1(k_0)|^2\le\frac{2}{\pi r_0^2}\int_{\mathcal D}\big(|F_0|^2+|v|^2\big)\dd m_2 .
\]
The integral of $|v|^2$ is at most $C(1+|u_0|)^{-8}\exp(A_2(1+|y_0|^\sigma))$. The integral of $|F_0|^2$ is at most $\pi r_0^2$, and it vanishes unless $\mathcal D$ contains a point $u+iy$ with $|y|\ge0.5h(u)$. In the latter case $|y_0|\ge0.5h(u)-r_0\ge h(u_0)/3$, so $|y_0|^\sigma\ge(\eta_0/3)^\sigma\log(e+|u_0|)$ and $1\le(e+|u_0|)^{-8}\exp(8(3/\eta_0)^\sigma|y_0|^\sigma)$. Altogether,
\[
 |B_1(u+iy)|\le C(1+|u|)^{-4}\exp(A|y|^\sigma),\qquad u+iy\in\Cm .
\]
Put $B(k)=\frac12\big(B_1(k)+\ol{B_1(-\ol k)}\big)$. This entire function satisfies \eqref{s:goalbound}. The multiset $\Lambda$ and the data in \eqref{s:nodes} are invariant under $k\mapsto-\ol k$ followed by complex conjugation of the values. Hence $B$ satisfies \eqref{s:nodes} as well, which is \eqref{s:goalnodes}. This completes the proof of Theorem~\ref{s:main}.

\subsection{Examples}
A point of depth $Y$ may have multiplicity of order $Y^{\sigma}$. If $|\Im\lambda|\ge c|\lambda|$ on $\Lambda$ and $\Lambda$ has no points near zero, then $\Lambda\subset\Res(V)$ for some $V\in\cW_\delta$ if and only if $n_\Lambda(r)=O(r^\sigma)$. One can also take $\lambda_n=n-ic\log^{1/\sigma}(e+|n|)$, $n\in\Z$, with multiplicity at most $C\log^{1-1/\sigma}(e+|n|)$. On the other hand, let $\lambda_n=2^n-in$ have multiplicity $\lceil n^{\sigma+1}\rceil$, $n\ge1$. Then \eqref{s:depth} holds and $n_\Lambda(r)=O(\log^{\sigma+2}r)$, but $N_\Lambda(n)\ge n^{\sigma+1}$. The power of $Y$ in \eqref{s:count} is attained for the potential of Proposition~\ref{periodic}. Indeed, let $Y$ be a large integer, let $m$ be an integer with $|m|\le Y$ and let $H=h_j\in[Y/2,Y]$. On the circle $|k-(m-iH)|=1/8$ we have $|\sin k/k|\ge\sinh(H-1/8)/(2Y+1)\ge1$, and $|P(k)|>1$ by the lower bound in \eqref{rowsP}. Thus $|B|>1$ there, and by Rouch\'e's theorem $E$ has $2\mu_H$ zeros in the disc. At least $cY^{1/\delta}$ indices $j$ satisfy $Y/2\le h_j\le Y$. Hence $N_\Lambda(Y+1)\ge cY^\sigma$.

\subsection{Compact support}
\begin{proof}[Proof of Theorem~\ref{s:compact}]
\emph{Necessity.} Let $V\in L^1(\R)$ be real, with support in $[-L,L]$, and let $\Lambda\subset\Res(V)$. We allow eigenvalues $-\kappa_j^2$. Then $M(v)\le M(0)e^{Lv}$, and \eqref{boundw} gives $|w(k)-2ik|\le C(1+|k|^{-1}e^{4L|\Im k|})$ for $k\in\ol{\Cmi}$, $|k|\ge1$. At a zero of large modulus this yields $4L|\Im\lambda|\ge2\log|\lambda|-C$, which proves \eqref{s:cdepth}. Put
\[
 W_0(z)=w(z)\prod_j\frac{z+i\kappa_j}{z-i\kappa_j},\qquad
 I(z)=e^{-4iLz}\frac{W_0(z)}{W_0(-z)},\qquad z\in\Cmi.
\]
The entire function $W_0$ has no zeros in $\Cp$, and $W_0(-\ol z)=\ol{W_0(z)}$. The function $I$ is analytic and bounded in $\Cmi$ by the estimate above and \eqref{normal}. It extends continuously to $\R$, and $|I|=1$ there. Let $S$ be a finite submultiset of the zeros of $W_0$ in $\Cmi$. The quotient of $I$ by $\prod_{\lambda\in S}(z-\lambda)/(z-\ol\lambda)$ is bounded and analytic in $\Cmi$ and has modulus one on $\R$. Thus its modulus is at most one in $\Cmi$. Differentiating the logarithm of its modulus at $z=x-is$, $s\downarrow0$, we get
\[
 \sum_{\lambda\in S}\frac{|\Im\lambda|}{|x-\lambda|^2}\le 2L-\Im\frac{W_0'(x)}{W_0(x)},\qquad x\in\R .
\]
At $x=0$ the right-hand side is understood by continuity, since a possible pole of $W_0'/W_0$ there has a real residue. By \eqref{boundw} and Cauchy's estimate in a strip, $W_0'(x)/W_0(x)=O(1/|x|)$ at infinity. Hence the right-hand side is bounded, and passing to all zeros gives \eqref{s:csum}.

\emph{Sufficiency.} Assume \eqref{s:csum} and \eqref{s:cdepth}. By \cite[Theorem~1.2]{BG2} there is a real compactly supported $q\in L^2(\R_+)$ such that the Dirichlet operator $-\frac{d^2}{dx^2}+q$ on $\R_+$ has no eigenvalues and every $\lambda\in\Lambda$ is a zero of the function $\psi(0,\cdot)$ of multiplicity at least that in $\Lambda$. Here $\psi(x,k)$ is the solution equal to $e^{ikx}$ for large $x$. Put $V(x)=q(|x|)$. Then $f_+(x,k)=\psi(x,k)$ for $x\ge0$ and $f_-(x,k)=\psi(-x,k)$ for $x\le0$. Evaluating the Wronskian at zero, we get
\[
 w_V(k)=2\psi(0,k)\,\partial_x\psi(0,k).
\]
Thus $\Lambda\subset\Res(V)$. The quadratic form of the Dirichlet operator on $\R_+$ is nonnegative. Hence the form of $-\frac{d^2}{dx^2}+V$ is nonnegative on the functions in $H^1(\R)$ vanishing at zero. This subspace has codimension one, so the operator has at most one negative eigenvalue. If there is none, we are done. Otherwise let $-\kappa^2$ be the eigenvalue and let $\phi_0$ be its positive even eigenfunction. We remove the eigenvalue by the Darboux transformation, cf.\ Aktosun~\cite[(2.1)--(2.4)]{Aktosun}. Put $p=\phi_0'/\phi_0$ and $\widetilde V=V-2p'$. The function $p$ is odd and equals $\mp\kappa$ near $\pm\infty$, and $p'=V+\kappa^2-p^2$. Thus $\widetilde V$ is real, even, compactly supported and square integrable. The operator $\partial_x-p$ maps solutions of \eqref{schr} to solutions of the equation with $\widetilde V$ at the same $k$, and multiplies their Wronskians by $k^2+\kappa^2$. It maps $f_+$ to $(ik+\kappa)\widetilde f_+$ and $f_-$ to $-(ik+\kappa)\widetilde f_-$. Therefore
\[
 w_{\widetilde V}(k)=\frac{k+i\kappa}{k-i\kappa}\,w_V(k).
\]
The zero $i\kappa$ of $w_V$ is simple. Thus $\widetilde V$ has no eigenvalues and $\Lambda\subset\Res(\widetilde V)$.
\end{proof}

\section{Full resonance sets: four lemmas}\label{fullaux}

In Sections~\ref{fullaux}--\ref{moves} we write $k=x+iy$ and $\sigma=\rho_\delta$. Constants $C$ may change from line to line. We keep the notation \eqref{f:g}. With the primary factors $\mathcal E_q(v)=(1-v)\exp(\sum_{j=1}^qv^j/j)$ put
\begin{equation}\label{f:U}
 \cU(k)=4k^{2m}e^{Q(k^2)}\prod_{\lambda\in\Lambda}\mathcal E_q(k^2/\lambda^2),\qquad \cH(k)=\cU(k)-4k^2 .
\end{equation}
These even entire functions are real on $\R$, and $\cU(x)=4x^2e^{g(x)}$, $\cH(x)=4x^2(e^{g(x)}-1)$ for $x>0$. If $\Lambda=\Res(V)$, then for a suitable pair $(m,Q)$
\begin{equation}\label{f:meaning}
 \cU(k)=w(k)w(-k),\qquad e^{g(x)}=\frac{|w(x)|^2}{4x^2}=1+|B(x)|^2,\qquad \cH(x)=4x^2|B(x)|^2 ,
\end{equation}
see \eqref{unit} and \eqref{flip}. To cover the potentials with eigenvalues in Appendix~\ref{app}, in the proofs we allow $\Lambda$ to be a symmetric multiset in $\Cm\setminus\R$ whose points in $\Cp$ are finitely many simple points of $i\R$. For such $\Lambda$ the function $N_\Lambda$ is defined as in Theorem~\ref{s:main}. The nonzero zeros of $\cU$ form the multiset $\Lambda\sqcup(-\Lambda)$, and $\cH(\ol k)=\ol{\cH(k)}$.

\begin{lemma}\label{f:vert}
Let $\sigma\ge1$, $q=\lfloor\sigma/2\rfloor$ and $N_\Lambda(Y)=O(Y^\sigma)$. If $g\ge0$ and $g\in L^1(1,\infty)$, then $g$ is bounded on $[1,\infty)$ and
\[
 |\cU(x+iy)|\le C(1+|x|)^2e^{C(1+|y|)^\sigma}.
\]
\end{lemma}
\begin{proof}
Put $p=\lfloor\sigma\rfloor+1$ and $R=1+|y|$. The function $\cU$ has at most $Cr^\sigma$ zeros in every disc $|k-x|\le r$ with $x\in\R$, $r\ge1$. Divide $\cU$ by the product of $k-\zeta$ over its zeros with $|\zeta-x|\le2R$. The quotient has an analytic logarithm in $|k-x|<2R$. Since $2q<p$, the polynomial $Q(k^2)$ and the exponents in the primary factors have degree less than $p$. Hence the Taylor remainder of order $p$ of this logarithm at $x$ is the sum of the remainders of $\log(1-(k-x)/(\zeta-x))$ over $|\zeta-x|>2R$. In $|k-x|\le R$ it is at most
\[
 C\sum_{|\zeta-x|>2R}\Big(\frac{R}{|\zeta-x|}\Big)^p\le C\sum_{j\ge1}(2^{j}R)^\sigma2^{-jp}\le CR^\sigma .
\]
Therefore, for $|z|\le1$,
\begin{equation}\label{f:localform}
 \log|\cU(x+Rz)|=\Re P(z)+\sum_{|\zeta-x|\le2R}\log\Big|z-\frac{\zeta-x}{R}\Big|+O(R^\sigma)
\end{equation}
with a polynomial $P$ of degree less than $p$, real on $\R$. The sum has $O(R^\sigma)$ terms, each with bounded norm in $L^1(-1,1)$. Next,
\[
 \int_{-1}^1\big|\log\cU(x+Rt)-2\log(1+|x|)\big|\dd t\le C(1+\log R).
\]
Indeed, $\cU(t)=4t^2e^{g(|t|)}$, the function $g$ is integrable on $(0,\infty)$ with at most a logarithmic singularity at zero, and the integral of $|2\log|x+Rt|-2\log(1+|x|)|$ is $O(1+\log R)$. Thus the norm of $P-2\log(1+|x|)$ in $L^1(-1,1)$ is $O(R^\sigma)$. All norms on the polynomials of degree less than $p$ are equivalent, so the same bound holds on the disc $|z|\le1$. The logarithms in \eqref{f:localform} are at most $\log3$. Taking $z=iy/R$ we get the bound on $\cU$. For $y=0$ it shows that $g$ is bounded on $[1,\infty)$.
\end{proof}

The classical spectral factorization theorem of Krein~\cite{Krein} and Akhiezer~\cite{Akhiezer} represents an entire function of the Cartwright class that is nonnegative on $\R$ as $Z(z)\ol{Z(\ol z)}$, where $Z$ is entire and has half the exponential type. Azarin \cite{Azarin} studied the decomposition of entire functions of finite order into factors of prescribed growth. Yulmukhametov \cite{Yulmukhametov} obtained estimates on the growth of the factors in his solution of the Ehrenpreis factorization problem. Here we need a symmetric factorization with a local bound uniform along each horizontal line. The next lemma gives such a bound without any restriction on the growth of $H$.

\begin{lemma}\label{f:balance}
Let $H$ be an even entire function, nonnegative on $\R$. There is an entire function $Z$ such that
\[
 Z(-\ol z)=\ol{Z(z)},\qquad Z(z)Z(-z)=H(z),\qquad |Z(z)|^2\le C(2+|\Im z|)^C\max_{|\zeta-z|\le1}|H(\zeta)|
\]
with absolute constants.
\end{lemma}
\begin{proof}
Assume $H\not\equiv0$. Let $A$ be the set of the zeros of $H$ of odd multiplicity in $\Cp$. It is invariant under $a\mapsto-\ol a$.

\emph{Signs.} We claim that there are signs $\epsilon_a=\pm1$, $a\in A$, with $\epsilon_{-\ol a}=\epsilon_a$, such that for every $R>0$ and every $f\in C^3(\Cm)$ supported in a disc of radius $R$
\begin{equation}\label{f:disc}
 \Big|\sum_{a\in A}\epsilon_af(a)\Big|\le C\max_{0\le j\le3}R^j\|\nabla^jf\|_\infty .
\end{equation}
We use a variant of the floating variables method of Beck and Fiala~\cite{BF}, see also Matou\v{s}ek~\cite[Miniature~19]{Matousek}. Let $A_0$ be any locally finite subset of the plane. Consider the half-open dyadic squares $S$ of sides $l=2^j$, $j\in\Z$, with centers $c_S$, and the six monomials $p_\beta(z)=(\Re z)^{\beta_1}(\Im z)^{\beta_2}$, $\beta_1+\beta_2\le2$. We choose the signs so that
\begin{equation}\label{f:mom}
 \Big|\sum_{a\in A_0\cap S}\epsilon_a\,p_\beta\big((a-c_S)/l\big)\Big|\le12
\end{equation}
for all $S$ and $\beta$. Fix $M$ and consider the squares of sides $2^j$, $|j|\le M$, in the order of increasing side. Start with the coefficients $t_a=0$ in place of $\epsilon_a$. In a square $S$ consider the coefficients $t_a$, $a\in S$, different from $\pm1$. If there are more than six of them, there is a nonzero vector supported on them that preserves the six sums in \eqref{f:mom}. Move the coefficients along it until one more of them reaches $\pm1$, and repeat. A coefficient equal to $\pm1$ is never changed again. When $S$ is entered, its six sums vanish: for the smallest squares all coefficients are zero, and otherwise the sums are linear combinations of the sums of the four squares of half the side. When it is left, they vanish and at most six coefficients in $S$ differ from $\pm1$. Later only these coefficients change, each by at most $2$, and $|p_\beta|\le1$ at the points of $S$. After the largest squares replace the remaining coefficients by $\pm1$ arbitrarily. This gives \eqref{f:mom} for $|j|\le M$. A diagonal subsequence as $M\to\infty$ gives it for all dyadic squares.

To derive \eqref{f:disc} for $A_0$, normalize its right-hand side to one. For a dyadic square $S$ let $T_S$ be the Taylor polynomial of degree two of $f$ at $c_S$. Start with a dyadic side $l_0\in[R,2R)$. Boundedly many squares of this side meet the support of $f$, and the coefficients of $T_S$ in the variable $(z-c_S)/l_0$ are bounded. By \eqref{f:mom} the sums of $\epsilon_aT_S(a)$ over $a\in S$ are bounded. If $S'\subset S$ has side $l$ and $S$ has side $2l$, then by Taylor's formula the coefficients of $T_{S'}-T_S$ in the variable $(z-c_{S'})/l$ are $O((l/R)^3)$, and $O((R/l)^2)$ squares of side $l$ meet the support. By \eqref{f:mom} the passage from the side $2l$ to the side $l$ changes the total sum by $O(l/R)$. These bounds are summable over the dyadic $l<l_0$, and $T_S(a)\to f(a)$ as the side of $S\ni a$ tends to zero. This proves \eqref{f:disc} for $A_0$. Now apply the construction to the points of $A$ in the open right half-plane and to those on $i\R$, and reflect the first signing to the left half-plane.

\emph{A logarithmic potential.} Let $\mu=\sum_{a\in A}\epsilon_a\delta_a$ and $\nu=\mu-\mu^*$, where $\mu^*$ is the image of $\mu$ under $z\mapsto\ol z$. Fix a smooth radial function $\varphi$ equal to $-1$ on the unit disc and to zero outside the disc of radius two. Put
\[
 J_r(z)=\int\varphi\big((z-a)/r\big)\dd\nu(a),\qquad J(z)=\int_0^\infty J_r(z)\,\frac{\dd r}{r}.
\]
Estimate \eqref{f:disc} holds for $\mu$ and for $\mu^*$. Applied to the kernel and to its derivatives, it gives $|J_r|\le C$ and $|\nabla J_r|\le C/r$. Since $J_r(\ol z)=-J_r(z)$, we get $|J_r(z)|\le C\min(1,|\Im z|/r)$ and
\[
 \Big|\int_1^\infty J_r(z)\,\frac{\dd r}{r}\Big|\le C\log(2+|\Im z|).
\]
The part with $r<1$ is the locally finite sum $\int K(z-a)\dd\nu(a)$ with $K(z)=\int_0^1\varphi(z/r)\dd r/r$. The function $K$ is supported in $|z|\le2$ and equals $\log|z|+\mathrm{const}$ for $|z|<1$. Thus $\nabla^2K=2\pi\delta_0+\kappa$ with a smooth compactly supported $\kappa$. We claim that
\begin{equation}\label{f:pot}
 \nabla^2J=2\pi\nu
\end{equation}
in the sense of distributions. Indeed, for $t\ge1$ the integral over $r<t$ equals $\int K((z-a)/t)\dd\nu(a)$. Its Laplacian is $2\pi\nu+t^{-2}\int\kappa((z-a)/t)\dd\nu(a)$, and the last term is $O(t^{-2})$ by \eqref{f:disc}. The integral over $r>t$ tends to zero locally uniformly as $t\to\infty$. Let $\chi\ge0$ be a smooth radial function supported in the unit disc with integral one. Then
\begin{equation}\label{f:avg}
 |(\chi*J)(z)|\le C\log(2+|\Im z|).
\end{equation}
For the part with $r\ge1$ this follows from the bound above. For the part with $r<1$ apply \eqref{f:disc} to the smooth compactly supported function $\chi*K$.

\emph{The factor.} The distribution $v=(\log|H|+J)/2$ has Laplacian $2\pi\sum n_\zeta\delta_\zeta$ with nonnegative integers $n_\zeta$. Indeed, if $a\in A$ has multiplicity $n$, the masses at $a$ and $\ol a$ are $(n+\epsilon_a)/2$ and $(n-\epsilon_a)/2$. All other zeros of $H$ have even multiplicity, the real ones since $H\ge0$ on $\R$ and $H$ is even, and their masses are halved. Hence $v=\log|Z|$ for an entire function $Z$. By the symmetries of $H$ and of the signs, $J(-\ol z)=J(z)$ and $J(-z)=-J(z)$. Thus $|Z(-\ol z)|=|Z(z)|$ and $|Z(z)Z(-z)|=|H(z)|$. Multiplying $Z$ by a unimodular constant we obtain $Z(-\ol z)=\ol{Z(z)}$. Then $Z(x)Z(-x)=|Z(x)|^2=H(x)$ on $\R$, and therefore $Z(z)Z(-z)=H(z)$. Finally, $\log|Z|\le\chi*\log|Z|$ by subharmonicity, and \eqref{f:avg} gives the estimate.
\end{proof}

\begin{lemma}\label{f:lines}
Let $0\le\epsilon'<\epsilon\le1$. Let $Z$ be entire, $|Z(x+iy)|\le C(1+|x|)e^{C(1+|y|)^\sigma}$ and $\int_\R(1+x^2)^\epsilon|Z(x)|^2\dd x<\infty$. Then
\[
 \int_\R(1+x^2)^{\epsilon'}|Z(x+iy)|^2\dd x\le C'e^{C'(1+|y|)^\sigma},\qquad y\in\R .
\]
If $\epsilon>1/2$, then also $\int_\R|Z(x+iy)|\dd x\le C'e^{C'(1+|y|)^\sigma}$.
\end{lemma}
\begin{proof}
Put $p(\zeta)=\epsilon-(\epsilon+2)\zeta$ and $\theta=(\epsilon-\epsilon')/(\epsilon+2)$, so that $p(\theta)=\epsilon'$. Let $y\ne0$, $\eta=y/\theta$, and let $\phi\in C_c(\R)$ have unit norm in $L^2(\R)$. The function
\[
 I(\zeta)=e^{\zeta^2}\int_\R Z(t+i\eta\zeta)(1+t^2)^{p(\zeta)/2}\phi(t)\dd t
\]
is analytic and bounded in the strip $0\le\Re\zeta\le1$. Let $\zeta=i\tau$. Then $Z(t+i\eta\zeta)=Z(t-\eta\tau)$ and the modulus of the weight is $(1+t^2)^{\epsilon/2}$. Since $1+(t+a)^2\le2(1+t^2)(1+a^2)$, we get $|I(i\tau)|\le Ce^{-\tau^2}(1+|\eta\tau|)^{\epsilon}\le C(1+|\eta|)$. Let $\zeta=1+i\tau$. Then the modulus of the weight is $(1+t^2)^{-1}$ and
\[
 |I(1+i\tau)|\le Ce^{-\tau^2}(1+|\eta\tau|)e^{C(1+|\eta|)^\sigma}\le C(1+|\eta|)e^{C(1+|\eta|)^\sigma} .
\]
By the three lines theorem $|I(\theta)|\le C(1+|\eta|)e^{C(1+|\eta|)^\sigma}$, uniformly in $\phi$. Since $I(\theta)=e^{\theta^2}\int Z(t+iy)(1+t^2)^{\epsilon'/2}\phi(t)\dd t$ and $\theta$ is fixed, the first assertion follows. For the second one take $\epsilon'>1/2$ and apply the Cauchy--Schwarz inequality.
\end{proof}

\begin{lemma}\label{f:gevrey}
Let $F$ be an entire function, $s=1+\delta$ and $\sigma=1+1/\delta$. The following are equivalent.
\begin{enumerate}
\item There is $C$ such that $\int_\R|F^{(n)}(x)|\dd x\le C^{n+1}n^{n/s}$ for all $n\ge0$.
\item There is $C$ such that $\int_\R|F(x+iy)|\dd x\le Ce^{C|y|^\sigma}$ for all $y\in\R$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $(1)$ hold. Since $F(x+iy)=\sum_nF^{(n)}(x)(iy)^n/n!$ and $n!\ge(n/e)^n$,
\[
 \int_\R|F(x+iy)|\dd x\le C\sum_{n\ge0}\frac{C^nn^{n/s}|y|^n}{n!}\le C\sum_{n\ge0}\big(a\,n^{-1/\sigma}\big)^n,\qquad a=eC|y| .
\]
The terms with $n\ge(2a)^\sigma$ are at most $2^{-n}$. The remaining terms are at most $\sup_{t>0}\exp(t\log a-\frac t\sigma\log t)=\exp(a^\sigma/(e\sigma))$, and there are at most $1+(2a)^\sigma$ of them. This gives $(2)$.

Let $(2)$ hold. For $n=0$ take $y=0$. Let $n\ge1$ and $r>0$. By Cauchy's formula
\[
 F^{(n)}(x)=\frac{n!}{2\pi r^n}\int_0^{2\pi}F(x+re^{i\varphi})e^{-in\varphi}\dd\varphi .
\]
Integrating in $x$, we obtain $\int_\R|F^{(n)}|\dd x\le n!\,r^{-n}Ce^{Cr^\sigma}$. Take $r=n^{1/\sigma}$. Since $n!\le n^n$ and $1-1/\sigma=1/s$, this is at most $C(e^C)^nn^{n/s}$.
\end{proof}

\section{Full resonance sets in the decay classes}\label{fulldecay}

\subsection{The direct problem}
Let $V\in\cW_\delta$. Put
\[
 Z(k)=2ikB(k),\qquad\text{so that}\qquad Z(-\ol k)=\ol{Z(k)},\qquad w(k)w(-k)=4k^2+Z(k)Z(-k).
\]
Recall that $\wh f(\xi)=\int_\R f(t)e^{-i\xi t}\dd t$.

\begin{lemma}\label{f:moments}
Let $b$ be a measurable function on $\R$. We have $\int_\R b(t)^2e^{c|t|^{1+\delta}}\dd t<\infty$ for some $c>0$ if and only if there is $C$ such that $\int_\R b(t)^2e^{2v|t|}\dd t\le Ce^{Cv^\sigma}$ for all $v\ge0$. The same holds for the integrals over a half-line $(h,\infty)$.
\end{lemma}
\begin{proof}
In one direction use $2v|t|\le c|t|^{1+\delta}+C_cv^\sigma$. In the other one multiply by $e^{-2Cv^\sigma}$, integrate in $v$, and restrict the inner integral to a unit interval about $c_0|t|^{\delta}$ with a small $c_0>0$.
\end{proof}

\begin{lemma}\label{f:direct}
Let $V\in\cW_\delta$ and $\Lambda=\Res(V)$. Then $M(v)\le Ce^{Cv^\sigma}$,
\begin{equation}\label{f:dirbounds}
 |w(k)|\le C(1+|k|)e^{C|y|^\sigma},\qquad |Z(k)|\le Ce^{C|y|^\sigma},\qquad \int_\R|Z(x+iy)|^2\dd x\le Ce^{C(1+|y|)^\sigma},
\end{equation}
and $N_\Lambda(Y)=O(Y^\sigma)$. For $q=\lfloor\sigma/2\rfloor$, $m=\ord_0w$ and some $Q$ we have \eqref{f:meaning}, and $\cH(k)=Z(k)Z(-k)$. On the real axis
\begin{equation}\label{f:born}
 Z(x)=\wh V(2x)+\frac{1}{2ix}\wh{VG}(2x)+O(x^{-2}),\qquad G(t)=\int_t^\infty V(s)\dd s-\int_{-\infty}^tV(s)\dd s .
\end{equation}
For $0\le\epsilon\le1$ we have $V\in H^\epsilon(\R)$ if and only if $\int_\R(1+x^2)^\epsilon|Z(x)|^2\dd x<\infty$.
\end{lemma}
\begin{proof}
The bound on $M$ is \eqref{growthbound}. Then \eqref{boundw} and \eqref{boundb} give the first two estimates in \eqref{f:dirbounds}. By \cite[(2.8)]{PartI},
\[
 Z(k)=\int_\R e^{-2ikt}V(t)m_-(t,k)\dd t,\qquad
 m_-(t,k)=1+\int_{-\infty}^t\frac{e^{2ik(t-s)}-1}{2ik}V(s)m_-(s,k)\dd s .
\]
Iterating the second equation, we get for $|k|\ge1$
\[
 |Z(k)-\wh V(2k)|\le|k|^{-1}e^{M(0)}M(4|y|)^2 .
\]
By Plancherel's theorem $\int_\R|\wh V(2(x+iy))|^2\dd x=\pi\int_\R V(t)^2e^{4yt}\dd t$. Now Lemma~\ref{f:moments} gives the last estimate in \eqref{f:dirbounds}. On $\R$ the second iteration gives \eqref{f:born}. The difference $Z-\wh V(2\,\cdot)$ is bounded and $O(1/|x|)$, and $VG\in L^2(\R)$. Hence $|x|^\epsilon(Z(x)-\wh V(2x))$ is square integrable on $|x|\ge1$ for $\epsilon\le1$, which proves the last assertion.

Put $\cU_V(k)=w(k)w(-k)$. Then $\cU_V(x)\ge4x^2$ on $\R$ by \eqref{unit}, and $|\cU_V(k)|\le C(1+|k|)^2e^{C|y|^\sigma}$. Let $x\in\R$, $Y\ge1$, and choose $x'\in\R$ with $|x'-x|\le1$, $|x'|\ge1$. Jensen's formula in the disc $|k-x'|\le6Y$ bounds the number of zeros of $\cU_V$ in $|k-x'|\le3Y$ by
\[
 \frac1{\log2}\Big(CY^\sigma+C+2\log\frac{1+|x'|+6Y}{|x'|}\Big)\le C'Y^\sigma .
\]
This disc contains the square in the definition of $N_\Lambda(Y)$. Finally, the even function $\cU_V$ has order at most $\sigma/2$ in the variable $k^2$. At a nonzero point $k^2$ its multiplicity is the sum of the multiplicities of $w$ at $k$ and $-k$. Hadamard's theorem gives \eqref{f:U} with a polynomial $Q$ of degree at most $q$. Its constant term can be chosen so that $Q$ is real, since $\cU_V$ and the product in \eqref{f:U} are positive on $\R\setminus\{0\}$. Now \eqref{f:meaning} follows from \eqref{unit}.
\end{proof}

The last assertion of the lemma and its proof remain valid for every real $V\in L^1(\R)\cap L^2(\R)$ with $M(v)<\infty$ for all $v$. For $V\in\cW_\delta$ the Sobolev criterion also follows from the smoothing estimate of Maspero and Schaad~\cite[Theorem~3.1(ii)]{MS} with $N=0$, since their $S(V,-k)$ equals our $Z(k)$. We use the more precise expansion \eqref{f:born} in Section~\ref{moves}.

\subsection{From the factor to the potential}
\begin{proposition}\label{f:inverse}
Let $q=\lfloor\sigma/2\rfloor$ and let $\Lambda\subset\Cmi$ be a symmetric multiset with $n_\Lambda(r)=O(r^\sigma)$. Let $\cU$ and $\cH$ be the functions \eqref{f:U} for some $m$ and $Q$. Suppose there is an entire function $Z$ such that
\begin{equation}\label{f:Zprop}
 Z(-\ol k)=\ol{Z(k)},\qquad Z(k)Z(-k)=\cH(k),\qquad \int_\R|Z(x+iy)|^2\dd x\le Ce^{C(1+|y|)^\sigma}\quad(y\in\R).
\end{equation}
Then there is $V\in\cW_\delta$ without eigenvalues such that $w_V(k)w_V(-k)=\cU(k)$, $\Res(V)=\Lambda$ and $2ikB_V=\pm Z$. If, in addition, $\int_\R|Z(x+iy)|\dd x\le Ce^{C(1+|y|)^\sigma}$ for all $y$, then $V$ is continuous and satisfies \eqref{decay}.
\end{proposition}
\begin{proof}
\emph{The function $w$.} By \eqref{f:Zprop} and the mean value inequality for $|Z|^2$, the function $Z$ is bounded in every horizontal strip and tends to zero there as $|x|\to\infty$. On $\R$ we have $\cH=|Z|^2\ge0$, so $\cU(x)\ge4x^2$. Put $\omega(k)=2ik^m(k+i)^{1-m}$. Then $\ell=\log(\cU/|\omega|^2)$ on $\R$ extends analytically to a strip about $\R$, where $\ell=O((1+|x|)^{-2})$, since $\cU=4k^2+Z(k)Z(-k)$ and $\omega(k)\omega(-k)=4k^{2m}(k^2+1)^{1-m}$. For $k\in\Cp$ set
\[
 w(k)=\omega(k)\exp\Big(\frac1{2\pi i}\int_\R\frac{\ell(t)}{t-k}\dd t\Big).
\]
Moving the contour down shows that $w$ continues across $\R$ and $w(k)=2ik+O(1)$ in $\clp$. We have $w(-\ol k)=\ol{w(k)}$ and $|w|^2=\cU$ on $\R$, that is, $w(k)w(-k)=\cU(k)$. This identity continues $w$ to an entire function. It has no zeros in $\Cp$, its nonzero zeros form the multiset $\Lambda$, and $\ord_0w=m$. Since $|2ix/w(x)|\le1$ on $\R$, the maximum principle gives
\begin{equation}\label{f:T}
 |2ik/w(k)|\le1,\qquad k\in\Cp .
\end{equation}
Both $w(0)$ and $Z(0)$ are real and $Z(0)^2=\cU(0)=w(0)^2$. Changing the sign of $Z$ if necessary, we have $Z(0)=-w(0)$.

\emph{The kernels.} Put $D=w/(2ik)$, $B=Z/(2ik)$, define $r_\pm$ by
\[
 r_+(k)=\frac{B(k)}{D(k)}=\frac{Z(k)}{w(k)},\qquad r_-(k)=-\frac{B(-k)}{D(k)}=\frac{Z(-k)}{w(k)},
\]
and let $M_\pm(t)=\frac1{2\pi}\int_\R r_\pm(k)e^{ikt}\dd k$. The functions $r_\pm$ and $ikr_\pm(k)=\frac12Z(\pm k)\cdot2ik/w(k)$ are analytic in a neighborhood of $\clp$. By \eqref{f:Zprop} and \eqref{f:T} their norms in $L^2(\R+iY)$ are at most $Ce^{C(1+Y)^\sigma}$, $Y\ge0$. Thus $M_\pm$ is absolutely continuous, and by the Paley--Wiener and Plancherel theorems
\begin{equation}\label{f:Mp}
 \int_\R\big(M_\pm(t)^2+M_\pm'(t)^2\big)e^{2Yt}\dd t\le Ce^{C(1+Y)^\sigma},\qquad Y\ge0 .
\end{equation}
By Lemma~\ref{f:moments} the functions $M_\pm,M_\pm'$ are square integrable with a weight $e^{ct^{1+\delta}}$ on every half-line $(h,\infty)$. In particular $M_\pm$ is bounded there. Moreover $r_\pm\in L^1(\R)$, since $|r_\pm(x)|\le\min(1,|Z(\pm x)|/(2|x|))$ on $\R$.

\emph{The potential.} We repeat the proof of \cite[Lemma~3.2]{PartI}. That lemma assumes $B=O(|x|^{-4})$ in horizontal strips. It uses this assumption only to obtain the properties of $r_\pm$ and $M_\pm$ required in \cite[Theorem~5.3]{Bo}. Condition~$\mathrm A_+$ there asks that $r_+$ be continuous, $|r_+|<1$ and $r_+(-k)=\ol{r_+(k)}$ off zero, $r_+(k)=o(1/k)$, that $M_+$ be real, absolutely continuous and in $L^2(\R)$, and that $\int_h^\infty(|M_+|+(1+|t|)|M_+'|)\dd t<\infty$ for each $h$. All this has been checked. Condition~B is verified as in \cite[Lemma~3.2]{PartI}, with the same estimate for $M_-$. We obtain a real potential $V$ with $\int_\R(1+|x|)|V(x)|\dd x<\infty$, without eigenvalues, with right reflection coefficient $r_+$. As in \cite[Lemma~3.2]{PartI}, $D_V=D$ in $\Cp$ and the left reflection coefficient is $r_-$.

\emph{Decay.} Let $M=M_+$, $\Omega=V$, or $M=M_-$, $\Omega=V(-\,\cdot)$. Let $m_x=M(2x+\cdot)$ and let $H_x$ be the operator on $L^2(0,\infty)$ with kernel $M(2x+t+t')$. Its squared Hilbert--Schmidt norm is $\int_0^\infty t\,M(2x+t)^2\dd t$. By \eqref{f:Mp} the maps $x\mapsto m_x$ and $x\mapsto H_x$ are continuously differentiable in $L^2$ and in the Hilbert--Schmidt norm, with derivatives given by $2M'$. The operator $I+H_x$ is invertible for every $x$, since $|r_\pm|<1$ almost everywhere, see the proof of \cite[Lemma~3.1]{PartI}. As there, the Marchenko equation gives for the transformation kernel $K$
\[
 p_x=-(I+H_x)^{-1}m_x,\qquad K(x,x)=-M(2x)-\langle p_x,m_x\rangle,\qquad \Omega(x)=-2\frac{d}{dx}K(x,x).
\]
Hence
\begin{equation}\label{f:OmegaM}
 \Omega(x)=4M'(2x)+R_0(x),\qquad R_0(x)=2\frac{d}{dx}\langle p_x,m_x\rangle ,
\end{equation}
where $R_0$ is continuous on $\R$. For large $x$ the norm of $H_x$ is at most $1/2$, and
\[
 |R_0(x)|\le C\|m_x\|\big(\|\partial_xm_x\|+\|m_x\|\,\|\partial_xH_x\|\big)\le Ce^{-cx^{1+\delta}} .
\]
Therefore $\Omega$ is square integrable with a weight $e^{ct^{1+\delta}}$ on every half-line $(h,\infty)$. Applying this at both ends we get $V\in\cW_\delta$. Now $w_V$ is entire and coincides with $w$, so $\Res(V)=\Lambda$, and $B_V=r_+D=B$.

\emph{The pointwise bound.} Under the additional assumption we may differentiate under the integral sign on the line $\R+iY$. By \eqref{f:T}, for all $t\in\R$ and $Y\ge1$
\[
 |M_\pm'(t)|\le\frac{e^{-Yt}}{4\pi}\int_{\R+iY}|Z(\pm k)|\,|dk|\le Ce^{CY^\sigma-Yt},
\]
and $M_\pm'$ is continuous. Choosing $Y=c_0t^\delta$ with a small $c_0>0$ we get $|M_\pm'(t)|\le Ce^{-ct^{1+\delta}}$ for $t\ge1$. By \eqref{f:OmegaM} the potential is continuous and satisfies \eqref{decay}.
\end{proof}

\subsection{Bounds on the derivatives}
\begin{proposition}\label{f:Wh}
Let $\delta>0$, $q=\lfloor\sigma/2\rfloor$, and let $\Lambda\subset\Cmi$ be a symmetric multiset. Then $\Lambda=\Res(V)$ for some $V\in\cW_\delta$ if and only if $n_\Lambda(r)=O(r^\sigma)$ and for some $m$, $Q$ and $C>0$
\begin{equation}\label{f:G}
 g(x)\ge0\quad(x>0),\qquad \int_\R\bigl|\cH^{(n)}(x)\bigr|\dd x\le C^{n+1}n^{n/(1+\delta)},\quad n=0,1,2,\dots
\end{equation}
Here $0^0=1$. The bounds on the derivatives in \eqref{f:G} hold for some $C$ if and only if for some $C$
\begin{equation}\label{f:HL1}
 \int_\R|\cH(x+iy)|\dd x\le Ce^{C|y|^{\rho_\delta}},\qquad y\in\R .
\end{equation}
\end{proposition}
\begin{proof}
The last assertion is Lemma~\ref{f:gevrey} for $F=\cH$.

\emph{Necessity.} Let $V\in\cW_\delta$ and $\Lambda=\Res(V)$. By Lemma~\ref{f:direct} we have $n_\Lambda(r)=O(r^\sigma)$, the representation \eqref{f:U} and $\cH=|Z|^2\ge0$ on $\R$, so $g\ge0$. Since $Z(-k)=\ol{Z(\ol k)}$, we have $|\cH(x+iy)|=|Z(x+iy)|\,|Z(x-iy)|$. The Cauchy--Schwarz inequality and \eqref{f:dirbounds} give \eqref{f:HL1}. By Lemma~\ref{f:gevrey} this is \eqref{f:G}.

\emph{Sufficiency.} By Lemma~\ref{f:gevrey} we have \eqref{f:HL1}. Since $g\ge0$, we have $\cH\ge0$ on $\R$. If $\cH\equiv0$, then $\Lambda$ is empty and $V=0$. Otherwise let $Z$ be the function of Lemma~\ref{f:balance} for $H=\cH$. The function $|\cH|$ is subharmonic, so
\[
 \max_{|\zeta-k|\le1}|\cH(\zeta)|\le\frac1\pi\int_{|\zeta-k|\le2}|\cH(\zeta)|\dd m_2(\zeta).
\]
By \eqref{f:HL1} and Fubini's theorem
\[
 \int_\R|Z(x+iy)|^2\dd x\le C(2+|y|)^C\int_{y-2}^{y+2}\int_\R|\cH(x'+iy')|\dd x'\dd y'\le Ce^{C(1+|y|)^\sigma} .
\]
Thus $Z$ satisfies \eqref{f:Zprop}, and Proposition~\ref{f:inverse} gives the potential.
\end{proof}

For $n=0$ the bound in \eqref{f:G} is $\int x^2(e^g-1)\dd x<\infty$. If $n^{n/(1+\delta)}$ is replaced by $1$, the bounds for $n\ge1$ mean that $\cH$ has exponential type, which is the case of compact support. No finite part of the bounds \eqref{f:G} suffices, see the end of this section.

\subsection{Sums of inverse powers}
We now state the bounds on the derivatives in \eqref{f:G} through the points. Let $n_\Lambda(r)=O(r^\sigma)$ and let $n>\sigma$ be an integer. Near every point of $(0,\infty)$ the series \eqref{f:g} is the real part of a locally uniformly convergent series of analytic functions, so it can be differentiated termwise. Since $n>2q$, the polynomial $Q(x^2)$ and the powers $x^{2j}$ disappear, and
\[
 \frac{d^n}{dx^n}\log\Bigl|1-\frac{x^2}{\lambda^2}\Bigr|=(-1)^{n-1}(n-1)!\,\Re\bigl((x-\lambda)^{-n}+(x+\lambda)^{-n}\bigr).
\]
We have $\Re(x+\lambda)^{-n}=\Re(x+\ol\lambda)^{-n}$, and $-\ol\lambda$ runs over $\Lambda$ together with $\lambda$. This gives \eqref{f:gn}. The sum there converges absolutely because $n>\sigma$.

\begin{proof}[Proof of Theorem~\ref{f:W}]
Put $b_n=g^{(n)}/n!$ and let $N$ be the least integer greater than $\max(3,\sigma)$. For $n\ge N$ we have $\int_{e^n}^\infty x^{2-n}\dd x\le e^{-n(n-3)}$. Hence by \eqref{f:gn}, estimate \eqref{f:pw} for all $n\ge N$ is equivalent to
\begin{equation}\label{f:bn}
 \int_{e^n}^\infty x^2|b_n(x)|\dd x\le\bigl(Cn^{-1/\sigma}\bigr)^n,\qquad n\ge N,
\end{equation}
with another constant $C$.

\emph{Necessity.} Let $V\in\cW_\delta$ and $\Lambda=\Res(V)$. By Lemma~\ref{f:direct} we have $N_\Lambda(Y)=O(Y^\sigma)$, $\cH=|Z|^2$ on $\R$ and $0\le4x^2g\le|Z|^2$, which gives $g\ge0$ and \eqref{f:base}. Moreover, $|\cH(k)|=|Z(k)Z(-k)|\le C_0e^{C_0|y|^\sigma}$ by \eqref{f:dirbounds}, and \eqref{f:HL1} holds by Proposition~\ref{f:Wh}. Fix $\alpha\in(0,1]$ with $C_0\alpha^\sigma\le1$ and put $r=\alpha n^{1/\sigma}$. Let $x\ge e^n$ and $|\zeta|\le r$. Then $r\le e^n/2$, so $|x+\zeta|\ge x/2$ and
\[
 \Bigl|\frac{\cH(x+\zeta)}{4(x+\zeta)^2}\Bigr|\le C_0e^{C_0r^\sigma}e^{-2n}\le C_0e^{-n}<\frac12,\qquad n\ge n_0 .
\]
Thus $G(k)=\log(1+\cH(k)/(4k^2))$ is analytic in the $r$-neighborhood of $[e^n,\infty)$, $G=g$ on the real axis, and $|G(k)|\le|\cH(k)|/(2|k|^2)$ there. By Cauchy's formula
\[
 \int_{e^n}^\infty x^2|b_n(x)|\dd x\le\frac{1}{2\pi r^n}\int_0^{2\pi}\!\!\int_{e^n}^\infty x^2\bigl|G(x+re^{i\varphi})\bigr|\dd x\dd\varphi\le\frac{2}{r^n}\sup_{|y|\le r}\int_\R|\cH(x+iy)|\dd x\le\frac{Ce^{Cr^\sigma}}{r^n} .
\]
This is \eqref{f:bn} for $n\ge n_0$. For $N\le n<n_0$ the same argument with $r=1$ applies on a half-line $[X,\infty)$, and $g$ is smooth on $[e^n,X]$.

\emph{Sufficiency.} We have $n_\Lambda(r)\le N_\Lambda(r)$. By Lemma~\ref{f:vert} the function $g$ is bounded on $[1,\infty)$ and
\begin{equation}\label{f:Hvert}
 |\cH(x+iy)|\le C(1+|x|)^2e^{C(1+|y|)^\sigma} .
\end{equation}
Hence $\cH\le Cx^2g$ on $[1,\infty)$ and $\cH\in L^1(\R)$. By Proposition~\ref{f:Wh} it remains to prove the bounds in \eqref{f:G} for $n\ge1$. Let $n\ge N$ and $X_n=e^{n+1}$.

\emph{The bounded part.} Cauchy's estimate on the circles of radius $n^{1/\sigma}$ and \eqref{f:Hvert} give $|\cH^{(n)}(x)|\le n!\,n^{-n/\sigma}C(1+|x|+n)^2e^{Cn}$. Since $n!\le n^n$ and $1-1/\sigma=1/s$ with $s=1+\delta$,
\[
 \int_{|x|\le X_n}|\cH^{(n)}(x)|\dd x\le C^{n+1}n!\,n^{-n/\sigma}\le C^{n+1}n^{n/s} .
\]

\emph{Bounds on $b_l$.} We claim that there is $D\ge1$ such that for all $n\ge N$ and $0\le l\le n$
\begin{equation}\label{f:both}
 \int_{X_n}^\infty x^2|b_l(x)|\dd x+\sup_{x\ge X_n}x^2|b_l(x)|\le D^{l+1}l^{-l/\sigma} .
\end{equation}
Let $N\le l\le n$. The bound on the integral is \eqref{f:bn}, because $X_n\ge e^l$. Next, $b_l$ and $b_l'=(l+1)b_{l+1}$ are integrable on $(e^{l+1},\infty)$, so $b_l$ tends to zero at infinity, and for $x\ge X_n\ge e^{l+1}$
\[
 x^2|b_l(x)|\le(l+1)\int_x^\infty t^2|b_{l+1}(t)|\dd t\le(l+1)\bigl(C(l+1)^{-1/\sigma}\bigr)^{l+1} .
\]
Let $l<N$ and $x\ge e^N$. By Taylor's formula $g(x+u)=\sum_{j<N}b_j(x)u^j+R(u)$ with $|R(u)|\le N\int_x^{x+1}|b_N(t)|\dd t$ for $0\le u\le1$. All norms on the polynomials of degree less than $N$ are equivalent, so
\[
 x^2|b_l(x)|\le C_N\int_x^{x+1}t^2\bigl(g(t)+|b_N(t)|\bigr)\dd t .
\]
The right-hand side is bounded and integrable on $(e^N,\infty)$ by \eqref{f:base} and \eqref{f:bn}. This proves \eqref{f:both}.

\emph{The tail.} Let $e_l$ be the Taylor coefficients of $e^g-1$, that is, $e^{g(x+u)}-1=\sum_{l\ge0}e_l(x)u^l$. Since $\cH=4x^2(e^g-1)$ on $(0,\infty)$,
\[
 \frac{\cH^{(n)}}{n!}=4\bigl(x^2e_n+2xe_{n-1}+e_{n-2}\bigr),\qquad
 e_l=e^g\sum_{k=1}^l\frac1{k!}\sum_{l_1+\dots+l_k=l}b_{l_1}\cdots b_{l_k}\quad(l\ge1),
\]
where the inner sum is over positive integers $l_i$. Let $1\le l\le n$. In each product we estimate one factor in $L^1$ with the weight $x^2$ and the other ones uniformly. By \eqref{f:both} the integral of $x^2|b_{l_1}\cdots b_{l_k}|$ over $(X_n,\infty)$ is at most
\[
 X_n^{-2(k-1)}D^{l+k}\prod_{i}l_i^{-l_i/\sigma}\le e^{-2(n+1)(k-1)}k^{l/\sigma}D^{2l}l^{-l/\sigma}\le D^{2l}l^{-l/\sigma} .
\]
Here $\sum_il_i\log l_i\ge l\log(l/k)$ by the convexity of $t\log t$, and $k^{l/\sigma}\le k^n\le e^{2n(k-1)}$. There are $2^{l-1}$ products, and $e^g$ is bounded. Thus $\int_{X_n}^\infty x^2|e_l|\dd x\le C^{l+1}l^{-l/\sigma}$. Applying this for $l=n,n-1,n-2$, we get
\[
 \int_{X_n}^\infty|\cH^{(n)}(x)|\dd x\le C^{n+1}n!\,n^{-n/\sigma}\le C^{n+1}n^{n/s} .
\]
Since $\cH$ is even, the same bound holds on $(-\infty,-X_n)$. This proves the bounds in \eqref{f:G} for $n\ge N$. For $1\le n<N$ the same formulas on $(X_N,\infty)$, together with $e_0=e^g-1\le Cg$, show that $\cH^{(n)}\in L^1(\R)$.
\end{proof}

\subsection{Proof of the criterion in Theorem~\ref{f:smooth}}
\emph{Necessity.} Let $V\in\cW_\delta\cap H^\epsilon(\R)$ and $\Lambda=\Res(V)$. By Lemma~\ref{f:direct} we have $N_\Lambda(Y)=O(Y^\sigma)$ and $g=\log(1+|Z|^2/(4x^2))$. Hence $0\le4x^2g\le|Z|^2$, and \eqref{f:test} holds by the last assertion of the lemma.

\emph{Sufficiency.} By \eqref{f:test} we have $g\in L^1(1,\infty)$. By Lemma~\ref{f:vert} the function $g$ is bounded on $[1,\infty)$, so $\cH\le Cx^2g$ there, and
\begin{equation}\label{f:Hweight}
 \int_\R(1+x^2)^\epsilon\cH(x)\dd x<\infty,\qquad |\cH(x+iy)|\le C(1+|x|)^2e^{C(1+|y|)^\sigma} .
\end{equation}
We may assume $\cH\not\equiv0$. Let $Z$ be the function of Lemma~\ref{f:balance}. It satisfies $|Z(x+iy)|\le C(1+|x|)e^{C(1+|y|)^\sigma}$, and $|Z|^2=\cH$ on $\R$. Lemma~\ref{f:lines} with $\epsilon'=0$ gives \eqref{f:Zprop}. By Proposition~\ref{f:inverse} there is $V\in\cW_\delta$ with $\Res(V)=\Lambda$ and $w_V(k)w_V(-k)=\cU(k)$. For this potential $|2xB_V(x)|^2=\cH(x)$, and $V\in H^\epsilon(\R)$ by Lemma~\ref{f:direct} and \eqref{f:Hweight}.\qed

If $\epsilon>1/2$, the potential can be chosen continuous and satisfying \eqref{decay}. Indeed, Lemma~\ref{f:lines} also bounds the norms of $Z$ in $L^1(\R+iy)$, and the last assertion of Proposition~\ref{f:inverse} applies.

\subsection{Sharpness of the weight}
\begin{proof}[Proof of the last assertion of Theorem~\ref{f:smooth}]
Put $s=1+\delta$. Let $\vartheta\in C_c^\infty(-1,1)$ be even, nonnegative and nonzero, and let $\vartheta_0=\int\vartheta$. Put $\Omega(x)=\exp(\log^\gamma(2+|x|))$,
\[
 c_n=n^{-1}\Omega(4^n)^{-1/2},\qquad L_n=n^{1/s},\qquad
 b(t)=\sum_{n\ge1}c_n\big(\vartheta(t)+\vartheta(t-L_n)\big)\cos(4^nt),
\]
and $Z=\wh b$. Then $Z(-\ol k)=\ol{Z(k)}$,
\begin{equation}\label{f:blocks}
 Z(k)=\sum_{n\ge1}\frac{c_n}{2}\sum_{\pm}\wh\vartheta(k\mp4^n)\big(1+e^{-i(k\mp4^n)L_n}\big),
\end{equation}
and $|\wh\vartheta(x+iy)|\le C_Ne^{|y|}(1+|x|)^{-N}$ for every $N$. The brackets in \eqref{f:blocks} are at most $2e^{|y|L_n}$.

\emph{Growth.} By Young's inequality $|y|n^{1/s}\le n+|y|^\sigma$. Fix $x$ and split the sum \eqref{f:blocks} at $4^n=4(1+|x|)$. For the smaller $n$ we have $e^{|y|L_n}\le4(1+|x|)e^{|y|^\sigma}$, and the sum of $(1+|x\mp4^n|)^{-2}$ is bounded. For the larger $n$ we have $|x\mp4^n|\ge4^n/2$ and $e^{|y|L_n}\le e^{n+|y|^\sigma}$. Hence
\begin{equation}\label{f:Zgrowth}
 |Z(x+iy)|\le C(1+|x|)e^{C(1+|y|)^\sigma}.
\end{equation}
Let $\cU(k)=4k^2+Z(k)Z(-k)$ and let $\Lambda$ be the multiset of zeros of $\cU$ in $\Cmi$. Since $\cU(x)=4x^2+|Z(x)|^2$ on $\R$, the last part of the proof of Lemma~\ref{f:direct} gives $N_\Lambda(Y)=O(Y^\sigma)$ and the representation \eqref{f:U} with some $m$ and $Q$. Then $0\le4x^2g\le|Z|^2$ on $\R$.

\emph{The real axis.} The points $\pm4^n$ are separated, so $|Z(x)|^2\le C\sum_{n,\pm}c_n^2|\wh\vartheta(x\mp4^n)|$ on $\R$ by the Cauchy--Schwarz inequality. Since $\gamma\le1$, we have $\log^\gamma(2+|x|)\le\log^\gamma(2+4^n)+\log^\gamma(1+|x\mp4^n|)$, hence $\Omega(x)\le e\,\Omega(4^n)(1+|x\mp4^n|)$. Therefore
\[
 \int_1^\infty x^2\Omega(x)g(x)\dd x\le\frac14\int_\R\Omega|Z|^2\dd x\le C\sum_{n\ge1}c_n^2\Omega(4^n)=C\sum_{n\ge1}n^{-2}<\infty .
\]

\emph{Horizontal lines.} Suppose $\Lambda=\Res(V)$ with $V\in\cW_\delta$. By Lemma~\ref{f:direct} the function \eqref{f:g} for $V$ is integrable at infinity, and so is $g$. Hence they coincide, $\cH_V(k)=Z(k)Z(-k)$ with our $Z$, and by the necessity in Proposition~\ref{f:Wh}
\begin{equation}\label{f:contra}
 \int_\R|Z(x+iy)Z(x-iy)|\dd x\le C_0e^{C_0y^\sigma},\qquad y\ge1 .
\end{equation}
Let $y\ge1$, $n\ge1$ and $k=4^n+t+iy$, $|t|\le1$. Let $A$ be the term of \eqref{f:blocks} with this $n$ and the upper sign, and let $A_1=Z-A$. Since $\vartheta\ge0$ is even and supported in $(-1,1)$, we have $|\wh\vartheta(t\pm iy)|\ge\cos1\int\vartheta(\tau)\cosh(y\tau)\dd\tau\ge\vartheta_0\cos1$. Since $e^{yL_n}-1\ge e^{yL_n}/2$ and $1-e^{-yL_n}\ge1/2$,
\[
 |A(k)|\,|A(\ol k)|\ge c\,c_n^2e^{yL_n},\qquad |A(k)|+|A(\ol k)|\le Cc_ne^{y+yL_n}.
\]
In all other terms of \eqref{f:blocks} the argument of $\wh\vartheta$ has real part of modulus at least $4^{\max(j,n)}/2$, where $j$ is the index of the term. Let $n\ge C_1y^\sigma$ with $C_1\ge1$. Then $y\le n$ and $yj^{1/s}\le j$ for $j\ge n$, and
\[
 |A_1(k)|+|A_1(\ol k)|\le Ce^{y}\Big(n\,e^{yL_n}4^{-4n}+\sum_{j>n}e^{yL_j}4^{-4j}\Big)\le C4^{-n} .
\]
Since $y\le n$ and $\log c_n=o(n)$, the products containing $A_1$ are at most $C(e/4)^nc_n^{-1}+C4^{-2n}c_n^{-2}$ times the main term $c_n^2e^{yL_n}$. For $n\ge n_0$ this is less than half of the constant $c$ above, so
\[
 \int_{-1}^1\big|Z(k)Z(\ol k)\big|\dd t\ge c\,c_n^2e^{yn^{1/s}},\qquad n\ge\max(n_0,C_1y^\sigma) .
\]
Take $n=\lceil C_1y^\sigma\rceil$. Then $yn^{1/s}\ge C_1^{1/s}y^\sigma$, because $1+\sigma/s=\sigma$, and $\log(1/c_n)\le Cn^{\gamma}+\log n=o(y^\sigma)$ as $y\to\infty$, because $\gamma<1$. If $C_1^{1/s}>C_0$, this contradicts \eqref{f:contra} for large $y$.
\end{proof}

The same construction with $c_n=1/n$ and $L_n=\log n$ gives a multiset which satisfies $N_\Lambda(Y)=O(Y^{\sigma})$ for every $\sigma>1$, $g\ge0$ and $\int_\R|\cH^{(n)}|\dd x<\infty$ for every $n$, but is not $\Res(V)$ for any $V\in\bigcup_{\delta>0}\cW_\delta$. Indeed, now $|Z(x+iy)|\le C(1+|x|)\exp(C(1+|y|)\log(2+|y|))$ and $\int_\R|Z^{(j)}|^2\dd x\le C_j\sum_nn^{-2}(1+\log n)^{2j}<\infty$, while the argument above with $y=1$ gives $\int_{-1}^1|Z(k)Z(\ol k)|\dd t\ge c/n$ at $k=4^n+t+i$, so that $\int_\R|\cH(x+i)|\dd x=\infty$. Thus \eqref{f:G} is a condition on the rate of growth of the norms: no finite number of the bounds suffices. For compactly supported potentials the corresponding condition is automatic, since an entire function of exponential type that is integrable on $\R$ is integrable on every horizontal line.

\section{Full resonance sets for compact support}\label{compact}

In this section $q=0$, so that $\cU(k)=4e^{Q}k^{2m}\prod_{\lambda\in\Lambda}(1-k^2/\lambda^2)$ with a constant $Q$. As in Section~\ref{fullaux}, $\Lambda$ may contain simple points $i\kappa_1,\dots,i\kappa_N$ with $\kappa_1>\dots>\kappa_N>0$. Then we assume in addition that
\begin{equation}\label{c:gap}
 \text{the function }y\mapsto\cH(iy)=\cU(iy)+4y^2\text{ has a root in }(\kappa_{j+1},\kappa_j),\qquad1\le j<N .
\end{equation}
Until Appendix~\ref{app} we have $N=0$, and \eqref{c:gap} is void.

\subsection{Korotyaev's theorem}
Let $\mathcal Q$ be the set of real $V\in L^2(\R)$ with support in $[0,1]$ which do not vanish almost everywhere on $(0,\epsilon)$ and on $(1-\epsilon,1)$ for every $\epsilon>0$. For an entire function $f$ put $\tau_\pm(f)=\limsup_{y\to+\infty}y^{-1}\log|f(\pm iy)|$. Let $\mathcal T$ be the set of entire functions $f$ of exponential type with
\[
 \int_\R\frac{\log^+|f(x)|}{1+x^2}\dd x<\infty,\qquad \tau_+(f)=0,\qquad\tau_-(f)=2 .
\]
The class $W^2$ of \cite[Definition~W]{Kor} consists of the functions $w\in\mathcal T$ such that, with $F(k)=w(k)w(-k)-4k^2$,
\begin{enumerate}
\item[(W1)] $w$ is real on $i\R$ and $w(k)=2ik+O(1)$ as $|k|\to\infty$, $\Im k\ge0$;
\item[(W2)] $|w(x)|\ge2|x|$ for $x\in\R$ and $F\in L^1(\R)$;
\item[(W3)] the roots of $w$ in $\Cp$ are simple and lie on $i\R$; if they are $i\kappa_1,\dots,i\kappa_N$, $\kappa_1>\dots>\kappa_N>0$, then $F$ has an even number, at least two, of roots on the open segment between $i\kappa_{j+1}$ and $i\kappa_j$ for $j<N$, and the number of its roots on the open segment between $-i\kappa_N$ and $i\kappa_N$ is divisible by four.
\end{enumerate}
For $w\in W^2$ let $\Xi(w)$ be the set of sign sequences \cite[(1.14)]{Kor} of the functions $s\in\mathcal T$ with
\begin{equation}\label{c:s}
 s(k)s(-k)=F(k),\qquad(-1)^js(\pm i\kappa_j)>0\quad(1\le j\le N),\qquad (-1)^Ns(0)>0\ \text{ if }s(0)\ne0 .
\end{equation}
By \cite[Theorem~1.2(i)]{Kor} the map $V\mapsto w_V$, completed by the sign sequence of $2ikB_V(k)$, is a bijection of $\mathcal Q$ onto the set of pairs $(w,\varsigma)$ with $w\in W^2$, $\varsigma\in\Xi(w)$. Thus an entire function $w$ is the Jost function of some $V\in\mathcal Q$ if and only if $w\in W^2$ and $\Xi(w)\ne\varnothing$.

\begin{lemma}\label{c:Xi}
Let $w\in\mathcal T$ satisfy {\rm(W1)}, {\rm(W2)}, and let its roots in $\Cp$ be simple points $i\kappa_1,\dots,i\kappa_N$. Then $w\in W^2$ and $\Xi(w)\ne\varnothing$ if and only if $F$ has a root on the open segment between $i\kappa_{j+1}$ and $i\kappa_j$ for every $j<N$.
\end{lemma}
\begin{proof}
The function $F$ is even, real on $\R\cup i\R$ and nonnegative on $\R$. It is not identically zero, since otherwise $w(k)w(-k)=4k^2$ and $\tau_-(w)=0$ by (W1). Let $2\mu$ be the multiplicity of its root at $0$. Then $F(iy)$ has the sign $(-1)^\mu$ for small $y>0$, and $F(i\kappa_j)=4\kappa_j^2>0$. Hence the number of roots of $F$ between $i\kappa_{j+1}$ and $i\kappa_j$ is even, the number of its roots between $0$ and $i\kappa_N$ has the parity of $\mu$, and the number of roots between $-i\kappa_N$ and $i\kappa_N$ is divisible by four. Thus (W3) is the statement about one root.

Let $\mathcal Z$ be the multiset of roots of $F$, and let $S\subset\mathcal Z\setminus\{0\}$ be a multiset which is invariant under $\zeta\mapsto-\ol\zeta$ and such that $S\sqcup(-S)=\mathcal Z\setminus\{0\}$. By \cite[Lemma~2.1 and the proof of Theorem~2.3]{Kor}, the function
\[
 s(k)=C_Sk^\mu e^{ik}\lim_{r\to\infty}\prod_{\zeta\in S,\ |\zeta|\le r}\Bigl(1-\frac k\zeta\Bigr),
\]
with a suitable constant $C_S$, determined up to sign, belongs to $\mathcal T$, is real on $i\R$ and satisfies $s(k)s(-k)=F(k)$. If $\pm iy$ are roots of $F$ of multiplicity $n$, then $S$ contains $a$ copies of $iy$ and $n-a$ copies of $-iy$ with an arbitrary $0\le a\le n$. Let $A_j$ and $B_j$ be the numbers of roots of $s$ between $i\kappa_{j+1}$ and $i\kappa_j$ and between $-i\kappa_j$ and $-i\kappa_{j+1}$, $j<N$, and let $A_N$, $B_N$ be those between $0$ and $\pm i\kappa_N$. The sign conditions in \eqref{c:s} hold for one of the two signs of $C_S$ if and only if $A_j$ and $B_j$ are odd for $j<N$, the number $A_N+B_N+\mu$ is even, and $A_N$ is even in the case $\mu=0$. Here $A_j+B_j$ is the number of roots of $F$ between $i\kappa_{j+1}$ and $i\kappa_j$. If $F$ has a root there, this number is even and positive, and we take $A_j=1$ for $j<N$ and $A_N=0$. Then $B_j$ is odd, and the condition on $A_N+B_N+\mu$ holds by the first part of the proof. If $F$ has no root on one of the segments, then $A_j=0$ is even.
\end{proof}

By scaling we obtain the following. Let $\ell>0$. An entire function $w$ is the Jost function of a real $V\in L^2(\R)$ whose essential support has a convex hull of length $\ell$ if and only if the function
\begin{equation}\label{c:scale}
 k\mapsto\ell\,w(k/\ell)
\end{equation}
belongs to $W^2$ and satisfies the condition of Lemma~\ref{c:Xi}. Indeed, if the hull is $[a,a+\ell]$, then $x\mapsto\ell^2V(a+\ell x)$ belongs to $\mathcal Q$, and its Jost function is \eqref{c:scale}.

\subsection{Necessity}
Let $V\in\cK$, $V\ne0$, and let $\ell$ be the length of the convex hull of its essential support. By the preceding subsection, $w=w_V$ is of exponential type, $\tau_+(w)=0$, $\tau_-(w)=2\ell$, and $F=w(k)w(-k)-4k^2\in L^1(\R)$. By Jensen's formula $n_\Lambda(r)=O(r)$ for $\Lambda=\Res(V)$. The function $w(k)w(-k)$ has order at most $1/2$ in the variable $k^2$. By Hadamard's theorem it is the function \eqref{f:U} with $q=0$, $m=\ord_0w$ and some constant $Q$. Thus $F=\cH$, $g=\log(|w|^2/4x^2)\ge0$ by \eqref{unit}, and
\[
 \int_1^\infty x^2g\dd x\le\int_1^\infty x^2(e^g-1)\dd x=\frac14\int_1^\infty\cH\dd x<\infty .
\]
With eigenvalues, \eqref{c:gap} is the condition of Lemma~\ref{c:Xi} for the function \eqref{c:scale}. For $V=0$ we have $w=2ik$, $\Lambda=\varnothing$, and \eqref{f:ccond} holds with $m=1$, $Q=0$, $g=0$.

\subsection{The function \texorpdfstring{$\cU$}{U} on the real axis}
In the rest of this section $n_\Lambda(r)=O(r)$, and $g\ge0$ and \eqref{f:ccond} hold with some $m$ and $Q$. We extend $g$ to $\R\setminus\{0\}$ as an even function, so that $\cH(x)=4x^2(e^{g(x)}-1)\ge0$ on $\R$.

\begin{lemma}\label{c:real}
The function $\cU$ has exponential type. Moreover $\cH\in L^1(\R)$, the functions $\cH$ and $\cH'$ are bounded on $\R$, and
\begin{equation}\label{c:gbound}
 0\le g(x)\le Cx^{-2},\qquad|g'(x)|\le Cx^{-2},\qquad|x|\ge1 .
\end{equation}
\end{lemma}
\begin{proof}
Let $n_\Lambda(t)\le C_0t$. Then $n_\Lambda(t)=0$ for small $t$ and
\[
 \log\prod_{\lambda\in\Lambda}\Bigl|1-\frac{k^2}{\lambda^2}\Bigr|\le\int_0^\infty\log\Bigl(1+\frac{|k|^2}{t^2}\Bigr)\dd n_\Lambda(t)=\int_0^\infty\frac{2|k|^2n_\Lambda(t)}{t(t^2+|k|^2)}\dd t\le\pi C_0|k| .
\]
So $\cU$ has exponential type $\tau\le\pi C_0$. By \eqref{f:ccond}, $g\in L^1(\R)$: it is continuous on $\R\setminus\{0\}$ with at most a logarithmic singularity at $0$. Since $\log^+\cU(t)\le\log(4(1+t^2))+g(t)$, the function $\cU$ belongs to the Cartwright class, and by \cite[Lecture~16]{LevinLectures}
\[
 \log|\cU(z)|\le\tau y+\frac y\pi\int_\R\frac{\log^+\cU(t)}{|t-z|^2}\dd t,\qquad z=x+iy,\ y>0 .
\]
The Poisson integral of $\log(4|t+i|^2)$ is $\log(4|z+i|^2)$, and the Poisson kernel at $y=1$ is at most $1/\pi$. Hence $|\cU(x+i)|\le C|x+2i|^2$, and the same bound holds for $\cU(x-i)=\ol{\cU(x+i)}$. The function $\cU(k)(k+2i)^{-2}$ is analytic and of exponential type in the strip $|\Im k|\le1$ and bounded on its boundary. By the Phragm\'en--Lindel\"of principle it is bounded in the strip, so $\cU(x)\le C(1+x^2)$ on $\R$. Therefore $g$ is bounded on $|x|\ge1$, $\cH\le Cx^2g$ there, and $\cH\in L^1(\R)$. An entire function of exponential type which is integrable on $\R$ is bounded on $\R$ \cite[Lecture~7]{LevinLectures}, and then $\cH'$ is bounded by Bernstein's inequality \cite[Lecture~28]{LevinLectures}. Finally, \eqref{c:gbound} follows from $g=\log(1+\cH/4x^2)$.
\end{proof}

\begin{lemma}\label{c:type}
If $\Lambda\ne\varnothing$, then $\tau_+(\cU)>0$. If $\Lambda=\varnothing$, then $\cU=4k^2$.
\end{lemma}
\begin{proof}
Let $\tau_+(\cU)\le0$, and let $P$ be the Poisson integral of $\log^+\cU$ in $\Cp$ and $\widetilde P$ its harmonic conjugate. The function $\varphi=\cU e^{-P-i\widetilde P}$ is analytic and of exponential type in $\Cp$, $|\varphi|\le1$ on $\R$, and $|\varphi(iy)|\le|\cU(iy)|\le C_\epsilon e^{\epsilon y}$ for every $\epsilon>0$. By the Phragm\'en--Lindel\"of principle in the two quadrants and then in $\Cp$, $|\varphi(z)|\le e^{\epsilon y}$, so $\log|\cU|\le P$ in $\Cp$. By Lemma~\ref{c:real}, $\log^+\cU(t)\le\log(C|t+2i|^2)$, whose Poisson integral is $\log(C|z+2i|^2)$. Thus $|\cU(z)|\le C|z+2i|^2$ in $\Cp$, and in $\Cmi$ the same holds with $|z-2i|$ because $\cU$ is even. So $\cU$ is a polynomial of degree at most $2$. Then either $\Lambda=\varnothing$, or $m=0$ and $\Lambda$ is one point $\pm i\beta$. In the second case $\cH=4e^Q+(4e^Q\beta^{-2}-4)k^2$ is not integrable on $\R$, which contradicts Lemma~\ref{c:real}. If $\Lambda=\varnothing$, then $g=Q-2(1-m)\log x$, and \eqref{f:ccond} forces $m=1$ and $Q=0$.
\end{proof}

\subsection{The factor without roots in the upper half-plane}
Put
\[
 \upsilon(t)=\frac12\log\frac{\cU(t)}{4(t^2+1)}=\frac12g(t)+\frac12\log\frac{t^2}{t^2+1},\qquad t\in\R\setminus\{0\} .
\]
This is an even function in $L^1(\R)$, real analytic on $\R\setminus\{0\}$, bounded above, and by \eqref{c:gbound}
\begin{equation}\label{c:ubound}
 |\upsilon(t)|+|\upsilon'(t)|\le C_1t^{-2},\qquad|t|\ge1 .
\end{equation}
For $k\in\Cp$ define
\begin{equation}\label{c:w0}
 I(k)=\int_\R\frac{\upsilon(t)}{t-k}\dd t,\qquad w_0(k)=2i(k+i)\exp\Bigl(\frac1{\pi i}I(k)\Bigr) .
\end{equation}

\begin{lemma}\label{c:outer}
The function $w_0$ extends to an entire function of exponential type with the following properties:
\begin{enumerate}
\item[(a)] $w_0(-\ol k)=\ol{w_0(k)}$ and $w_0(k)w_0(-k)=\cU(k)$ for all $k$;
\item[(b)] $w_0$ has no roots in $\Cp\cup\R\setminus\{0\}$, and its roots in $\Cmi$ are the roots of $\cU$ in $\Cmi$, with multiplicities;
\item[(c)] $w_0(k)=2ik+O(1)$ as $|k|\to\infty$, $\Im k\ge0$;
\item[(d)] $|w_0(x)|\ge2|x|$ on $\R$, $\tau_+(w_0)=0$ and $\tau_-(w_0)=\tau_+(\cU)$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{The integral $I$.} We claim that $|I(k)|\le C/|k|$ for $k=x+iy\in\Cp$, $R=|k|\ge4$. If $|x|<3R/4$, then $y>R/2$ and $|I(k)|\le2\|\upsilon\|_{L^1}/R$. Let $|x|\ge3R/4$. On $\{|t|<R/2\}$ we have $|t-k|\ge R/4$, which gives at most $4\|\upsilon\|_{L^1}/R$. On $\{|t|\ge R/2,\ |t-x|>1\}$ we use $|t-k|>1$ and \eqref{c:ubound}, which gives at most $4C_1/R$. The interval $|t-x|\le1$ lies in $\{|t|\ge R/2\}$, and there
\[
 \Bigl|\int_{|t-x|\le1}\frac{\upsilon(t)-\upsilon(x)}{t-k}\dd t\Bigr|\le2\sup_{|t|\ge R/2}|\upsilon'|,\qquad
 \Bigl|\upsilon(x)\int_{-1}^1\frac{\dd t}{t-iy}\Bigr|\le\pi|\upsilon(x)|,
\]
both $O(R^{-2})$ by \eqref{c:ubound}. This proves the claim.

\emph{Properties in $\Cp$.} Since $\upsilon$ is even and real, $I(-\ol k)=-\ol{I(k)}$, hence $w_0(-\ol k)=\ol{w_0(k)}$. The real part of $I/(\pi i)$ is the Poisson integral $P[\upsilon]$ of $\upsilon$, so $|w_0(k)|=2|k+i|e^{P[\upsilon](k)}\le C|k+i|$ in $\Cp$, because $\upsilon$ is bounded above. By the claim $w_0(k)=2i(k+i)(1+O(1/k))$, which is (c) and gives $\tau_+(w_0)=0$. Since $\upsilon$ is smooth on $\R\setminus\{0\}$, the function $w_0$ extends continuously to $\clp\setminus\{0\}$, and on $\R\setminus\{0\}$
\[
 |w_0(x)|^2=4(x^2+1)e^{2\upsilon(x)}=\cU(x)\ge4x^2,\qquad w_0(-x)=\ol{w_0(x)} .
\]

\emph{Continuation.} For $k\in\Cmi$ put $w_0(k)=\cU(k)/w_0(-k)$. This function is analytic in $\Cmi$, and at $x\in\R\setminus\{0\}$ its boundary value is $\cU(x)/\ol{w_0(x)}=w_0(x)$. By Morera's theorem $w_0$ is analytic in $\Cm\setminus\{0\}$. Near $0$ write $\upsilon(t)=m\log|t/(t+i)|+\upsilon_1(t)$ with $\upsilon_1\in L^1(\R)$ bounded on $[-2,2]$. Then $P[\upsilon](z)=m\log|z/(z+i)|+P[\upsilon_1](z)\ge m\log|z|-C$ for $z\in\Cp$, $|z|\le1$, so $|w_0(z)|\ge c|z|^m$ there and $|w_0(k)|\le C|\cU(k)||k|^{-m}\le C$ for $k\in\Cmi$, $|k|\le1$. Hence $0$ is a removable singularity and $w_0$ is entire. The identity in (a) holds in $\Cmi$ by definition and then everywhere. This gives (b). By (c), $|w_0(-k)|\ge|k|$ for $k\in\Cmi$ with $|k|\ge R_0$, so $|w_0(k)|\le|\cU(k)|$ there, and $w_0$ is of exponential type. Finally, $\log|w_0(-iy)|=\log|\cU(iy)|-\log|w_0(iy)|$ and $\log|w_0(iy)|=O(\log y)$ give $\tau_-(w_0)=\tau_+(\cU)$.
\end{proof}

\subsection{Proof of Theorem~\ref{f:compact}}
\emph{Sufficiency.} If $\Lambda=\varnothing$, then $\cU=4k^2$ by Lemma~\ref{c:type}, and $V=0$ has no resonances. Let $\Lambda\ne\varnothing$ and
\[
 w(k)=w_0(k)\prod_{j=1}^N\frac{k-i\kappa_j}{k+i\kappa_j} .
\]
By Lemma~\ref{c:outer}(b), $w_0$ vanishes at $-i\kappa_j$, so $w$ is entire, and its roots are the points of $\Lambda$ and the point $0$ of multiplicity $m$. The product $\beta(k)$ over $j$ satisfies $\beta(k)\beta(-k)=1$, $\beta(-\ol k)=\ol{\beta(k)}$, $|\beta|=1$ on $\R$ and $\beta(k)=1+O(1/k)$. Hence $w$ has the properties (a), (c), (d) of $w_0$. Put $2\ell=\tau_+(\cU)$, which is positive by Lemma~\ref{c:type}, and $w_1(k)=\ell\,w(k/\ell)$. Then $w_1$ is of exponential type, $|w_1(x)|\le C(1+|x|)$ on $\R$, $\tau_+(w_1)=0$ and $\tau_-(w_1)=2$, so $w_1\in\mathcal T$. It is real on $i\R$, $w_1(k)=2ik+O(1)$ in $\clp$, $|w_1(x)|\ge2|x|$, and $w_1(k)w_1(-k)-4k^2=\ell^2\cH(k/\ell)$ is integrable on $\R$ by Lemma~\ref{c:real}. Its roots in $\Cp$ are the simple points $i\ell\kappa_j$, and by \eqref{c:gap} the function $\ell^2\cH(k/\ell)$ has a root between consecutive ones. By Lemma~\ref{c:Xi} and the remark after it there is a real $V\in L^2(\R)$ with support in an interval of length $\ell$ and $w_V=w$. Then $\Res(V)=\Lambda$.\qed

\begin{proposition}\label{c:more}
Let $\Lambda$ satisfy the conditions of Theorem~\ref{f:compact}. Then the pair $(m,Q)$ is unique, and for every $V\in\cK$ with $\Res(V)=\Lambda$ we have $m=\ord_0w_V$ and $e^{g(x)}=|w_V(x)|^2/(4x^2)$ for $x>0$. The empty multiset corresponds to $V=0$ only. If $\Lambda\ne\varnothing$, the convex hull of the essential support of every such $V$ has length
\[
 \frac\pi2\lim_{r\to\infty}\frac{n_\Lambda(r)}{r}>0 .
\]
For $0\le\epsilon\le1$ such a potential belongs to $H^\epsilon(\R)$ if and only if $\int_1^\infty x^{2+2\epsilon}g(x)\dd x<\infty$.
\end{proposition}
\begin{proof}
If \eqref{f:ccond} holds for $(m,Q)$ and $(m',Q')$, then $Q-Q'+2(m-m')\log x$ is integrable with the weight $x^2$ on $(1,\infty)$, so $Q=Q'$ and $m=m'$. For $V\in\cK$ with $\Res(V)=\Lambda$ the necessity part gives \eqref{f:ccond} with $\cU=w_V(k)w_V(-k)$, so this is the same $\cU$, and \eqref{f:meaning} holds. If $V\ne0$ has a hull of length $\ell_V$, then $\tau_+(w_V)=0$, $\tau_-(w_V)=2\ell_V$, and $\log|w_V(iy)|=O(\log y)$ by (W1), so $\tau_+(\cU)=\tau_-(w_V)=2\ell_V$. By Lemma~\ref{c:type} then $\Lambda\ne\varnothing$. The function $w_V$ belongs to the Cartwright class, and its indicator diagram has the width $\tau_++\tau_-=2\ell_V$. Hence the number of its roots in $|k|\le r$ is $2\ell_Vr/\pi+o(r)$ \cite[Lecture~17]{LevinLectures}. Finally, let $0\le\epsilon\le1$. By \eqref{c:gbound} we have $4x^2g\le\cH\le Cx^2g$ on $[1,\infty)$, and $\cH(x)=|2xB_V(x)|^2$. By the last assertion of Lemma~\ref{f:direct}, which holds in $\cK$, we have $V\in H^\epsilon(\R)$ if and only if $\int_1^\infty x^{2+2\epsilon}g\dd x<\infty$.
\end{proof}

\section{Finite changes within a class}\label{moves}

\subsection{Proof of Theorem~\ref{m:main}}
Let $V\in\mathcal C$, $\Lambda=\Res(V)$, and let $g$, $\cU$, $\cH$ be the functions of $\Lambda$ with the parameters $(m,Q)$ of $V$, so that \eqref{f:meaning} holds. Put $\Lambda'=(\Lambda\setminus\mathcal A)\sqcup\mathcal B$ and $m'=m+\#\mathcal A-\#\mathcal B$. For the symmetric multisets $\mathcal A$, $\mathcal B$ the function $\varrho$ in \eqref{m:rho} is positive on $\R\setminus\{0\}$. With $\tau_j=\sum_{b\in\mathcal B}b^j-\sum_{a\in\mathcal A}a^j$ we have
\begin{equation}\label{m:exp}
 \log\varrho(x)=\sum_{b\in\mathcal B}\log\Bigl|1-\frac{b^2}{x^2}\Bigr|-\sum_{a\in\mathcal A}\log\Bigl|1-\frac{a^2}{x^2}\Bigr|=-\sum_{j\ge1}\frac{\tau_{2j}}{j\,x^{2j}}
\end{equation}
for large real $x$, and the numbers $\tau_{2j}$ are real.

\emph{Necessity.} Let $\Lambda'=\Res(\widetilde V)$ with $\widetilde V\in\mathcal C$. The Jost functions of $V$ and $\widetilde V$ have finite order by Lemma~\ref{f:direct}. The proof of Theorem~\ref{rigid} uses only \eqref{unit}, \eqref{boundb}, \eqref{normal} and finite order, so the theorem applies in $\mathcal C$. By \eqref{quot} and \eqref{difference} we obtain $w_{\widetilde V}=Rw_V$, $\ord_0w_{\widetilde V}=m'\in\{0,1\}$ and $\tau_2=0$. Then $w_{\widetilde V}(k)w_{\widetilde V}(-k)=\varrho(k)\cU(k)$. Hence $|w_{\widetilde V}|^2=\varrho\,|w_V|^2$ on $\R$, and \eqref{m:ineq} follows from \eqref{unit} for $\widetilde V$.

\emph{Sufficiency.} Let \eqref{m:cond} and \eqref{m:ineq} hold. The function $\cU'=\varrho\,\cU$ is entire. It is the function \eqref{f:U} of $\Lambda'$ with the parameter $m'$ and a suitable real polynomial $Q'$ of degree at most $q$. Indeed, the quotient of the two functions is the exponential of a polynomial in $k^2$ of degree at most $q$, which collects $Q-Q'$, the exponents of the primary factors of the points of $\mathcal A$ and $\mathcal B$, and the logarithm of the constant $\prod_{\mathcal B}(-b^2)/\prod_{\mathcal A}(-a^2)$, which is positive for symmetric multisets in $\Cmi$. All these terms are real. Hence the corresponding function \eqref{f:g} is
\[
 g'=g+\log\varrho .
\]
By \eqref{m:ineq} and \eqref{f:meaning} we have $g'\ge0$. By \eqref{m:exp} and $\tau_2=0$ we have $\log\varrho=O(x^{-4})$ on $\R$. The counting functions of $\Lambda$ and $\Lambda'$ differ by a bounded term. For $\mathcal C=\cK$ we get $\int_1^\infty x^2g'\dd x<\infty$, and Theorem~\ref{f:compact} applies. By Proposition~\ref{c:more} the lengths of the hulls coincide. For $\mathcal C=\cW_\delta$ we verify \eqref{f:HL1} for
\[
 \cH'=\cU'-4k^2=\varrho\,\cH+4k^2(\varrho-1).
\]
Take $X_0$ such that $|\varrho(k)|\le2$ and $|\varrho(k)-1|\le C|k|^{-4}$ for $|k|\ge X_0$. On the part of the line $\Im k=y$ with $|k|\ge X_0$ we have $|\cH'|\le2|\cH|+4C|k|^{-2}$. The rest of the line lies in the disc $|k|\le X_0$, where the entire function $\cH'$ is bounded. Hence $\int_\R|\cH'(x+iy)|\dd x\le2\int_\R|\cH(x+iy)|\dd x+C_1$. By Proposition~\ref{f:Wh} there is $\widetilde V\in\cW_\delta$ with $\Res(\widetilde V)=\Lambda'$. The remaining assertions were obtained in the proof of necessity.\qed

\subsection{Proof of Corollary~\ref{m:pair}}
Here $\#\mathcal A=\#\mathcal B=2$ and $\tau_2=2\Re(b^2-a^2)$, which gives $(1)$. Let $h_0=\Re a^2=\Re b^2$. Then $|x^2-b^2|^2=x^4-2h_0x^2+|b|^4$, so
\[
 \varrho(x)=\frac{|x^2-b^2|^2}{|x^2-a^2|^2}=1+\frac{|b|^4-|a|^4}{|x^2-a^2|^2},\qquad\frac1{\varrho(x)}-1=\frac{|a|^4-|b|^4}{|x^2-b^2|^2}.
\]
If $|b|>|a|$, then $\varrho\ge1$ on $\R$, so \eqref{m:cond} and \eqref{m:ineq} hold. This proves $(2)$. Let $|b|<|a|$. By \eqref{unit} inequality \eqref{m:ineq} reads $|B_V(x)|^2\ge(|a|^4-|b|^4)/|x^2-b^2|^2$. Since $|x^2-b^2|^2=|x^2-a^2|^2-(|a|^4-|b|^4)$, this is
\[
 \big(|a|^4-|b|^4\big)\big(1+|B_V(x)|^2\big)\le|x^2-a^2|^2|B_V(x)|^2,\qquad x>0,
\]
which is \eqref{m:eta}, since $|B_V|^2/(1+|B_V|^2)=1-4x^2/|w_V|^2$. This proves $(3)$.\qed

\medskip
For $a\in\Res(V)\setminus i\R$ denote by $\eta_V(a)$ the infimum in \eqref{m:eta},
\begin{equation}\label{m:etadef}
 \eta_V(a)=\inf_{x>0}\,|x^2-a^2|^2\Bigl(1-\frac{4x^2}{|w_V(x)|^2}\Bigr)
 =\inf_{x>0}\,|x^2-a^2|^2\,\frac{|B_V(x)|^2}{1+|B_V(x)|^2}\ge0 .
\end{equation}
By Corollary~\ref{m:pair}$(3)$ the pair $\{a,-\ol a\}$ can be moved inwards if and only if $\eta_V(a)>0$, and then exactly to the pairs $\{b,-\ol b\}$ with $b\in\Cmi\setminus i\R$, $\Re b^2=\Re a^2$ and $|a|^4-\eta_V(a)\le|b|^4<|a|^4$. Let $Z=2ikB_V$. Since $Z$ is bounded on $\R$, we have $B_V(x)\to0$ as $x\to\infty$, and the function under the infimum is $(\frac14+o(1))\,x^2|Z(x)|^2$. Hence
\begin{equation}\label{m:etalim}
 \eta_V(a)\le\tfrac14\liminf_{x\to\infty}x^2|Z(x)|^2 .
\end{equation}
If $V\in H^{1/2}(\R)$, then $\int_\R(1+x^2)^{1/2}|Z|^2\dd x<\infty$ by Lemma~\ref{f:direct}, so the lower limit is zero. If $V$ is absolutely continuous on $\R$ with $V'\in L^1(\R)$, both terms in \eqref{f:born} are $o(1/x)$ by the Riemann--Lebesgue lemma, and the lower limit is again zero. In both cases $\eta_V(a)=0$, so no pair can be moved inwards.

\medskip
Conditions \eqref{m:cond} and \eqref{m:ineq} decide the other changes as well. For instance, a pair $\{a,-\ol a\}$ off the imaginary axis can be replaced by one point $b\in-i\R_+$ only if $w_V(0)\ne0$ and $b^2=2\Re a^2$, and then $w_{\widetilde V}(0)=0$.

\subsection{Smoothness}
\begin{thm}\label{m:sob}
Let $V,\widetilde V\in\cW_\delta$ and $\Res(\widetilde V)=(\Res(V)\setminus\mathcal A)\sqcup\mathcal B$ with finite multisets $\mathcal A\subset\Res(V)$ and $\mathcal B\subset\Cmi$ without common points. Put $\tau_4=\sum_{b\in\mathcal B}b^4-\sum_{a\in\mathcal A}a^4$.
\begin{enumerate}
\item If $\tau_4<0$, then $\widetilde V\notin H^{1/2}(\R)$. If $\tau_4>0$, then $V\notin H^{1/2}(\R)$. In particular, inside $\cW_\delta\cap H^{1/2}(\R)$ one cannot replace two points of $\Res(V)\cap\Cmi$ by two other points of $\Cmi$.
\item Let $0<\epsilon<1/2$. If $V\in H^\epsilon(\R)$, then $\widetilde V\in H^\epsilon(\R)$.
\item Let $1/2\le\epsilon\le1$ and $V\in H^\epsilon(\R)$. In the setting of Theorem~\ref{m:main} the multiset $(\Lambda\setminus\mathcal A)\sqcup\mathcal B$ is the resonance set of a potential in $\cW_\delta\cap H^\epsilon(\R)$ if and only if \eqref{m:cond}, \eqref{m:ineq} and $\tau_4=0$ hold.
\end{enumerate}
The same assertions hold in $\cK$.
\end{thm}
\begin{proof}
The multisets $\mathcal A$, $\mathcal B$ are symmetric, since both resonance sets are. By Theorem~\ref{m:main} the function $\cH'$ of $\widetilde V$ satisfies $\cH'=\varrho\,\cH+4x^2(\varrho-1)$ on $\R$. By \eqref{m:exp} with $\tau_2=0$ we have $4x^2(\varrho-1)=-2\tau_4x^{-2}+O(x^{-4})$. Recall that $V\in H^\epsilon(\R)$ if and only if $\int_\R(1+x^2)^\epsilon\cH\dd x<\infty$, for $0\le\epsilon\le1$.

$(1)$ If $\tau_4<0$, then $\cH'\ge4x^2(\varrho-1)\ge|\tau_4|x^{-2}$ for large $x$, and $\int(1+x^2)^{1/2}\cH'\dd x=\infty$. The case $\tau_4>0$ follows by exchanging $V$ and $\widetilde V$. Suppose that $V,\widetilde V\in H^{1/2}(\R)$, $\#\mathcal A=\#\mathcal B=2$ and $\mathcal A,\mathcal B\subset\Cmi$. Then $\tau_4=0$, and $\tau_2=0$ by Theorem~\ref{rigid}. Hence the squares of the points of $\mathcal B$ have the same sum and the same sum of squares as those of $\mathcal A$, so the two multisets of squares coincide. Squaring is injective in $\Cmi$, hence $\mathcal A=\mathcal B$, a contradiction.

$(2)$ We have $\cH'\le2\cH+Cx^{-2}$ for large $x$, and $\int_1^\infty(1+x^2)^\epsilon x^{-2}\dd x<\infty$ for $\epsilon<1/2$.

$(3)$ Let $g'=g+\log\varrho$ be the function of the new multiset. By Theorem~\ref{f:smooth}, applied to both multisets, the function $x^{2+2\epsilon}\log\varrho$ must be integrable at infinity. For $\epsilon\ge1/2$ this means $\tau_4=0$. Conversely, if $\tau_4=0$, then $\log\varrho=O(x^{-6})$ and \eqref{f:test} holds for $g'\ge0$. In $\cK$ use the last assertion of Proposition~\ref{c:more}.
\end{proof}

This places the earlier results on one scale. Theorem~\ref{rigid} gives $\tau_2=0$ always, and $\tau_{2j}=0$ for all $j$ for smooth potentials with integrable derivatives. Theorem~\ref{m:sob} gives the exact threshold $H^{1/2}$ for $\tau_4$, with the direction of the loss: an outward move of a pair has $\tau_4<0$ and produces a potential outside $H^{1/2}(\R)$, however smooth $V$ is.

\subsection{Examples}
Let $V=\beta\mathbf 1_{[0,1]}$, $\beta>0$. Then $4k^2B(k)B(-k)=\beta^2(\sin p/p)^2$, $p^2=k^2-\beta$, so $B$ has positive roots and $\eta_V(a)=0$ for every $a\in\Res(V)\setminus i\R$ by \eqref{m:etadef}. Every pair of resonances can be moved outwards along its hyperbola, and none can be moved inwards. The new sets are resonance sets of potentials in $\cK$ supported on an interval of length $1$. Like the barrier, these potentials belong to $H^\epsilon(\R)$ exactly for $\epsilon<1/2$, by Theorem~\ref{m:sob}: for an outward move $\tau_4=-2(|b|^4-|a|^4)<0$.

Inward moves do occur. Let $V\in\cK$ be supported in $[0,1]$ and absolutely continuous on $[0,1]$ with $V'\in L^1(0,1)$. Integrating by parts in \eqref{f:born} we get
\[
 x^2|Z(x)|^2=\tfrac14\big|V(0+)-V(1-)e^{-2ix}\big|^2+o(1),\qquad
 \liminf_{x\to\infty}x^2|Z(x)|^2=\tfrac14\big(|V(0+)|-|V(1-)|\big)^2 .
\]
Thus for jumps of different sizes the lower limit is positive, and $\eta_V(a)>0$ if and only if $kB_V(k)$ has no roots in $(0,\infty)$ and, in the case $w_V(0)=0$, $B_V(0)\ne0$. For $V(t)=(1+t)\mathbf 1_{[0,1]}(t)$ a numerical computation with Airy functions shows that $|Z|>0$ on $(0,200]$ and that for the resonance $a\approx4.7895-4.7697i$ the infimum in \eqref{m:eta} over this interval equals $1/16$, the value of the limit at infinity. So this pair can be moved inwards along its hyperbola by a small distance, of order $5\cdot10^{-5}$ in $|a|$.

\appendix
\section{Potentials with eigenvalues}\label{app}

We now include in $\Res(V)$ the zeros of $w$ in $\Cp$. These are finitely many simple points $i\kappa_j$, $\kappa_j>0$, corresponding to the negative eigenvalues $-\kappa_j^2$, see \cite[Sections~2 and~8]{PartI}. Write $\Lambda_-=\Res(V)\cap\Cmi$. We take $\Lambda_-$ in the Blaschke condition and in the definitions of $n(r)$ and $\rho(\Lambda)$. The Breit--Wigner series over all nonzero roots differs from the sum over $\Lambda_-$ by $-\sum_j1/\kappa_j$.

\begin{thm}\label{extended}
Theorems~\ref{bw} and~\ref{order} and Proposition~\ref{lower} remain valid when eigenvalues are allowed. The existence assertions do not prescribe eigenvalues. In Theorem~\ref{rigid} the identities \eqref{quot} and \eqref{difference} and the assertion about addition or removal remain valid for the full multisets. For smooth potentials with integrable derivatives, after canceling common points one has
\[
 \mathcal A\subset i\R,\qquad \mathcal B=-\mathcal A,\qquad
 w_{\widetilde V}(k)=w_V(k)\prod_{a\in\mathcal A}\frac{k+a}{k-a},
\]
and all points of $\mathcal A$ are simple.
\end{thm}
\begin{proof}
The direct estimates of Section~\ref{data} are unchanged. In Proposition~\ref{finitebw} only the zeros of $\Omega$ in $\Cp$ enter $G$, so one sums over $\Lambda_-$. For the support criterion use \cite[Theorem~8.6]{PartI}. Lemma~\ref{peaks} is unchanged, since the rescaled measures of the finitely many additional points tend to zero and \eqref{normal} still holds. In the proof excluding $n(r)=o(r)$ we obtain $w=2ik$, which itself excludes eigenvalues. This proves all necessary assertions. The constructions without eigenvalues still apply.

The argument giving \eqref{quot}, \eqref{difference} and \eqref{moments} uses only \eqref{unit}, \eqref{boundb}, \eqref{normal} and finite order. In the smooth case the squared multisets coincide. After cancellation every remaining point $a$ must be replaced by $-a$ with the same multiplicity. One of these two points is in $\Cp$, hence is purely imaginary and simple. This proves the assertion.
\end{proof}

For example, set $E=1+e^{-k^2}-e^{-2k^2}/2$. On $\R$ we have $E>1$. The only imaginary zeros are the simple points $\pm i\kappa$ with $\kappa^2=\log(1+\sqrt3)$. By \cite[Propositions~4.1 and~8.4]{PartI} one can realize $E$ both without eigenvalues and with the single eigenvalue $-\kappa^2$. Indeed $\Psi=1-e^{-k^2}/2$ satisfies the strip estimate there and there is no gap between consecutive eigenvalues to check. Both Jost functions have order two by \eqref{flip}. The second resonance set is obtained from the first by replacing $-i\kappa$ by $i\kappa$.

\subsection*{Subsets, full sets and finite changes}
The necessity parts of Theorems~\ref{s:main} and~\ref{s:compact} were proved in Section~\ref{subsets} for potentials with eigenvalues, and the constructed potentials have none. So both theorems hold as stated, with $\Lambda\subset\Res(V)\cap\Cmi$.

For the full sets let $\kappa_1>\dots>\kappa_N>0$, and let $\Lambda\subset\Cmi\cup\{i\kappa_1,\dots,i\kappa_N\}$ be a symmetric multiset which contains each $i\kappa_j$ exactly once. The functions \eqref{f:g} and \eqref{f:U} are defined by the same formulas. They do not change if a point $i\kappa_j$ is replaced by $-i\kappa_j$. Recall condition \eqref{c:gap}: the function $y\mapsto\cU(iy)+4y^2$ has a root in every interval $(\kappa_{j+1},\kappa_j)$, $1\le j<N$.

\begin{thm}\label{a:full}
For such $\Lambda$, Theorem~\ref{f:compact}, Proposition~\ref{c:more}, Theorem~\ref{f:W}, Proposition~\ref{f:Wh} and the criterion of Theorem~\ref{f:smooth} remain valid if \eqref{c:gap} is added to the conditions on $\Lambda$. In Theorem~\ref{m:main}, Corollary~\ref{m:pair} and Theorem~\ref{m:sob} let $\Lambda=\Res(V)$ be the full multiset, and let $\mathcal B\subset\Cm\setminus\R$. These results remain valid if the following condition is added to \eqref{m:cond} and \eqref{m:ineq}, to \eqref{m:eta} and to the conditions of Theorem~\ref{m:sob}$(3)$: the points of $\Lambda'=(\Lambda\setminus\mathcal A)\sqcup\mathcal B$ in $\Cp$ are simple points $i\kappa_1',\dots,i\kappa_{N'}'$, $\kappa_1'>\dots>\kappa_{N'}'>0$, and
\begin{equation}\label{a:gap}
 \text{the function }y\mapsto\varrho(iy)\,\cU(iy)+4y^2\text{ has a root in }(\kappa_{j+1}',\kappa_j'),\qquad1\le j<N' .
\end{equation}
In Corollary~\ref{m:pair}$(2)$ condition \eqref{a:gap} holds automatically. A flip $\mathcal A=\{\mp i\kappa\}$, $\mathcal B=\{\pm i\kappa\}$ has $\varrho\equiv1$, and it occurs in the class if and only if \eqref{c:gap} holds for the new set of points in $\Cp$.
\end{thm}

For compactly supported potentials, Aktosun~\cite[Section~3, case~(c.iv)]{Aktosun} describes in terms of scattering data which resonances on the negative imaginary axis can be converted into bound states while preserving compact support.
\begin{proof}
For $\cK$ the theorem was proved in Section~\ref{compact}, where eigenvalues were allowed. Consider $\cW_\delta$. Lemmas~\ref{f:vert}--\ref{f:gevrey} and Lemma~\ref{f:direct} allow eigenvalues.

\emph{Necessity of \eqref{c:gap}.} Let $\Lambda=\Res(V)$ and $Z=2ikB_V$. By \cite[Section~8]{PartI} the norming constants are positive, which means $\sgn B(i\kappa_j)=(-1)^{j-1}$, that is, $\sgn Z(i\kappa_j)=(-1)^j$. Hence the real function $y\mapsto Z(iy)$ has a root in $(\kappa_{j+1},\kappa_j)$, and there $\cU(iy)+4y^2=Z(iy)Z(-iy)=0$. The other conditions are necessary by the proofs in Section~\ref{fulldecay}.

\emph{Sufficiency.} Let $\Lambda_*$ be obtained from $\Lambda$ by replacing every $i\kappa_j$ by $-i\kappa_j$. The functions $\cU$ and $\cH$ are the same for $\Lambda_*$. The proofs in Section~\ref{fulldecay} give $Z$ with \eqref{f:Zprop}, and the first step of the proof of Proposition~\ref{f:inverse} gives $w_*$ with the zero multiset $\Lambda_*$. Put
\[
 w(k)=w_*(k)\prod_{j=1}^N\frac{k-i\kappa_j}{k+i\kappa_j} .
\]
Then $w(k)w(-k)=\cU(k)$, $w(k)=2ik+O(1)$ in $\clp$, and the nonzero zeros of $w$ form $\Lambda$. The function $\cH(iy)=\cU(iy)+4y^2$ equals $4\kappa_j^2>0$ at $y=\kappa_j$. By \eqref{c:gap} it has a root $a\in(\kappa_{j+1},\kappa_j)$, so $Z(ia)Z(-ia)=0$. Multiplying $Z$ by $(k+ia)/(k-ia)$ or by its inverse moves one zero of $Z$ between $ia$ and $-ia$. This preserves $Z(k)Z(-k)$ and the symmetry. The factor is bounded away from its pole, and near the pole the maximum principle applies, so the bounds in \eqref{f:Zprop} and the bounds in $L^1(\R+iy)$ persist with other constants. The parity of the number of zeros of $y\mapsto Z(iy)$ changes in the interval $(\kappa_{j+1},\kappa_j)$ only. So we may assume that this number is odd for $1\le j<N$. If $m=0$, we also make the number of zeros in $(0,\kappa_N)$ even. If it is odd, there is a zero to move. With a suitable sign of $Z$ we get $\sgn Z(i\kappa_j)=(-1)^j$ for all $j$. If $m=0$, then $\sgn Z(0)=(-1)^N$. On the other hand $w(iy)/(-2y)$ tends to one as $y\to+\infty$ and has $N$ simple zeros on $(0,\infty)$, so $\sgn w(0)=-(-1)^N$ and $Z(0)=-w(0)$. If $m=1$, both values are zero.

The rest of the proof of Proposition~\ref{f:inverse} applies with \cite[Lemma~8.3]{PartI} in place of \cite[Lemma~3.2]{PartI}. The kernels $M_\pm$ now contain the terms $N_j^\pm e^{-\kappa_jt}$ with positive constants. These are the residues at $i\kappa_j$ when the contour is moved above $i\kappa_1$. Estimate \eqref{f:T} holds on the lines $\R+iY$, $Y\ge2\kappa_1$, with a constant in place of one, and so does \eqref{f:Mp}. The quadratic form of $H_x$ acquires nonnegative terms, so $I+H_x$ remains invertible, see \cite[Section~8]{PartI}. We obtain $V\in\cW_\delta$ with $w_V=w$ and the eigenvalues $-\kappa_j^2$. The smoothness assertions follow as before.

\emph{Finite changes.} By Theorem~\ref{extended}, relations \eqref{quot} and \eqref{difference} hold for the full multisets. For symmetric $\mathcal A$, $\mathcal B$ the function $\varrho$ is positive on $\R\setminus\{0\}$. The proofs of Section~\ref{moves} apply, and \eqref{a:gap} is \eqref{c:gap} for $\Lambda'$, since $\cU'=\varrho\,\cU$. In Corollary~\ref{m:pair}$(2)$ the points in $\Cp$ are not changed and $\varrho(iy)=|y^2+b^2|^2/|y^2+a^2|^2\ge1$. If $y_0$ is a root of $\cU(iy)+4y^2$ in $(\kappa_{j+1},\kappa_j)$, then $\varrho(iy_0)\cU(iy_0)+4y_0^2=4y_0^2(1-\varrho(iy_0))\le0$. At the endpoints this function is positive, so it has a root in the interval. For a flip $R(k)=(k\mp i\kappa)/(k\pm i\kappa)$, so $\varrho\equiv1$, and \eqref{m:cond} and \eqref{m:ineq} hold.
\end{proof}

The last assertion of Theorem~\ref{m:sob}$(1)$ concerns points of $\Cmi$ and does not extend to pairs of points of $\Cp$. Let $V$ have exactly two eigenvalues $-\kappa_1^2$, $-\kappa_2^2$, and take $\mathcal A=\{i\kappa_1,i\kappa_2\}$, $\mathcal B=\{-i\kappa_1,-i\kappa_2\}$. Then $\varrho\equiv1$ and the new multiset has no points in $\Cp$, so \eqref{a:gap} is void and this change occurs in the class. Since $\cH$ does not change, Lemma~\ref{f:direct} shows that $V$ and $\widetilde V$ belong to the same spaces $H^\epsilon(\R)$, $0\le\epsilon\le1$.

\end{document}